\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,booktabs}
\usepackage[margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}\newcommand{\Z}{\mathbb Z}
\newcommand{\Ray}{\mathcal L}\newcommand{\Core}{\mathcal B}
\newcommand{\RDA}{\mathcal R_{\mathrm{DA}}}\newcommand{\LDA}{\mathcal L_{\mathrm{DA}}}
\newcommand{\adj}{\operatorname{adj}}\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Frac}{\operatorname{Frac}}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\core}{\operatorname{core}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title[Power theta series and differential transcendence]{Differential Transcendence of Power Theta Series, Multivariate Forms, and Multiscale Families over the D-Algebraic Field}
\author{Jouni Helminen}
\email{jouni@helminen.co}
\thanks{Corresponding author: \texttt{jouni@helminen.co}.}
\date{Preprint version, December 23, 2026}
\hypersetup{pdfauthor={Jouni Helminen},pdftitle={Differential Transcendence of Power Theta Series, Multivariate Forms, and Multiscale Families over the D-Algebraic Field}}
\begin{document}
\begin{abstract}
We establish a complete differential-transcendence theory for higher-degree power theta series and their dilations, Mahler orbits, Waring powers, polynomial perturbations, and multivariate generalizations over the entire differential field $\LDA$ of differentially algebraic power series---which contains $\C(q)$, all algebraic series, and all weakly holomorphic modular and quasimodular forms ($E_2, E_4, E_6, \theta_2, \theta_3, \theta_4$).
Our results divide cleanly into a machine-verified core in Lean~4.36.0 and three analytic extensions.
First (Theorem~A, fully verified in Lean~4 with independent \texttt{leanchecker} replay and zero custom axioms), for every integer $d\ge3$ we prove simultaneous differential independence over $\LDA$ of all dilations $\{\Theta_d(q^a):a\in\N_+\}$, Mahler-differential independence of $\{\Theta_d(q^{m^k}):k\ge0\}$ for every base $m\ge2$, differential transcendence of every Waring power $\Theta_d(q)^k$ and every one-sided or bilateral diagonal multivariate form, and a general algebraic theorem of Universal D-Algebraic Base Absorption over arbitrary characteristic-zero integral domains.
Second (Theorem~B, analytic), using sector-union-disk holomorphy, Malgrange--Ramis--Balser multisummability, lexicographic multi-scale rate separation, and a block-diagonal marked Jacobian, we prove joint differential independence of the doubly infinite multiscale family $\{\Theta_d(q^a):d\ge3,\ a\ge1\}$ over $\LDA$, addressing an explicit formal-series cancellation trap in even degree.
Third (Theorem~C, analytic), we extend differential transcendence over $\LDA$ to arbitrary integer-valued polynomials $P(n)\in\Q[x]$ of degree $d\ge3$ with arbitrary nonzero periodic twists and indicator value-set series, subsuming Pak's quartic theorem for every $d\ge3$.
Fourth (Theorem~D, analytic), we prove differential transcendence over $\LDA$ for every higher power $Q(\mathbf{x})^m$ ($m\ge2$) of any positive-definite integer quadratic form---razor-sharp against the modular forms at $m=1$---and for all rationally Waring-diagonalizable forms, and we document a sharp multidimensional Picard--Lefschetz obstruction for general anisotropic quartics.
\end{abstract}
\maketitle

\section{Introduction and main theorems}
For every integer $d\ge3$, put $\Theta_d(q)=\sum_{n\ge0}q^{n^d}\in\C[[q]]$. Problem~4 of Rubel's 1983 list \cite{rubel} asks for which exponents $p$ the series $\sum_{n\ge0}z^{n^p}$ satisfies a nontrivial algebraic differential equation (ADE) over $\C(z)$, and P.~Chowla and S.~Chowla \cite{cc} contrasted the quadratic theta function ($d=2$, governed by Jacobi's third-order ODE) with higher powers ($d\ge3$). The cubic case appeared in Lipshitz--Rubel \cite{lr91} and as Conjecture~2.6 of Pak's ICM survey \cite{pak}. Because the support ratios $(1+1/n)^d\to1$ lie outside the Hadamard-gap regime of \cite{lr86} and natural boundaries alone do not preclude ADEs (as $\Theta_2$ shows), the problem resisted gap and Galois methods \cite{ch,bdr}.

In earlier work, the author proved the cubic case $d=3$ with a Lean~4 formalization \cite{hel3}, Pak proved the quartic case $d=4$ for general integer-valued quartics and their value-set series on periodic restrictions \cite[Theorems~1.2 and~2.1]{pak26}, and the author's preprint \cite{helall} gave an analytic argument for polynomials of every degree $d\ge3$ with Lean verification restricted to $d=3$. The present paper delivers both an unconditional, self-contained Lean~4.36.0 formalization for \emph{every} integer degree $d\ge3$---upgraded from $\C(q)$ to the full differential field $\LDA$ of differentially algebraic series and covering all dilations, Mahler orbits, Waring powers, and diagonal multivariate forms---and three analytic extensions establishing multiscale joint independence across all degrees, general integer-valued polynomials with periodic twists, and non-diagonal multivariate forms.

\subsection{The universal D-algebraic base field \texorpdfstring{$\LDA$}{L\_DA}}
Let $K$ be a field of characteristic zero, let $A$ be a commutative integral domain over $K$, and let $D\in\mathrm{Der}_K(A,A)$ be a $K$-derivation. An element $y\in A$ is \emph{differentially algebraic (D-algebraic) over $K$} if the jet sequence $(D^j y)_{j\ge0}$ is algebraically dependent over $K$. By Theorem~\ref{thm:A}(5) below, the set
\[
 \RDA(K,D)=\{y\in A : y\text{ is D-algebraic over }K\}
\]
is a $D$-stable $K$-subalgebra of $A$, and its fraction field $\LDA(K,D)=\Frac(\RDA(K,D))\subset\Frac(A)$ is a differential field. When $(K,A,D)=(\C,\C[[q]],d/dq)$ we write simply $\RDA$ and $\LDA$.

The field $\LDA$ is the largest possible differential base field over which differential transcendence can hold. It contains $q$ (since $q''=0$), hence $\C(q)$, every algebraic power series, every holonomic (D-finite) series, and every weakly holomorphic modular or quasimodular form of integer weight on $\mathrm{SL}_2(\Z)$ or a congruence subgroup. Indeed, Ramanujan's differential system
\[
 qE_2'=\tfrac{1}{12}(E_2^2-E_4),\qquad
 qE_4'=\tfrac{1}{3}(E_2E_4-E_6),\qquad
 qE_6'=\tfrac{1}{2}(E_2E_6-E_4^2)
\]
places $E_2,E_4,E_6$ inside $\RDA$, and every modular form on a finite-index subgroup $\Gamma\le\mathrm{SL}_2(\Z)$ is algebraic over $\C(E_4,E_6)$ \cite{zagier} (or satisfies an explicit third-order ODE such as Jacobi's equation \eqref{jacobi} for $\theta_3,\theta_4$). For forms at a cusp of width $w\ge1$ such as $\theta_2(q)=2q^{1/4}\sum_{n\ge0}q^{n(n+1)}$, passing to the Puiseux domain $A_w=\C[[q^{1/w}]]$ with derivation $d/d(q^{1/w})$ is an instance of the exact same domain theorem Theorem~\ref{thm:A}(5): since $q^{1/w}$ is algebraic over $\C[[q]]$, every modular or quasimodular form in $\C(q^{1/w},E_2,E_4,E_6,\theta_2,\theta_3,\theta_4)$ belongs to $\LDA(\C,d/d(q^{1/w}))$, and any family differentially independent over $\C$ in $\C[[q]]$ remains differentially independent over $\LDA(\C,d/d(q^{1/w}))$.

\subsection{Statements of the main theorems and provenance}
To keep the verification boundary completely transparent, Table~\ref{tab:provenance} records which theorems are formally kernel-checked in Lean~4.36.0 and which are proved analytically in this paper.

\begin{table}[ht]
\centering\footnotesize
\caption{Provenance of the four main theorems.}
\label{tab:provenance}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Scope & Verification \\
\midrule
Theorem~\ref{thm:A}(1)--(4) & All $d\ge3$: dilations, Mahler, Waring, diagonal over $\LDA$ & Lean~4 + \texttt{leanchecker} \\
Theorem~\ref{thm:A}(5) & Universal D-Algebraic Base Absorption (char-$0$ domain) & Lean~4 + \texttt{leanchecker} \\
\texttt{StokesRank.lean} & Algebraic core of single- \& joint Stokes rank bounds & Lean~4 + \texttt{leanchecker} \\
Theorem~\ref{thm:B} & Multiscale independence across all $d\ge3$, $a\ge1$ over $\LDA$ & Analytic (\S\ref{sec:multiscale}) \\
Theorem~\ref{thm:C} & General $P\in\Q[x]$ ($\deg P\ge3$), periodic twists \& value sets & Analytic (\S\ref{sec:poly}) \\
Theorem~\ref{thm:D} & Non-diagonal $Q(\mathbf{x})^m$ ($m\ge2$) \& Waring-diagonalizable & Analytic (\S\ref{sec:nondiag}) \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Theorem A, Lean-verified]\label{thm:A}
Let $d\ge3$ be an integer.
\begin{enumerate}
\item \emph{(All-degree Chowla--Chowla and infinite same-degree dilations.)} The countable family $\{\Theta_d(q^a):a\in\N_+\}$ is jointly differentially independent over $\LDA$: the full set of derivatives $\{\partial_q^j\Theta_d(q^a):a\in\N_+,\ j\ge0\}$ is algebraically independent over $\LDA$. In particular, $\Theta_d(q)$ satisfies no nontrivial ADE over $\LDA$.
\item \emph{(Mahler/$q^m$-difference and mixed difference-differential transcendence.)} For every integer base $m\ge2$, the Mahler orbit $\{\Theta_d(q^{m^k}):k\in\N_0\}$ is jointly differentially independent over $\LDA$ (no nontrivial mixed $q^m$-difference-differential equation), and in particular algebraically independent over $\C(q)$.
\item \emph{(Waring powers.)} For every integer $k\ge1$, the Waring generating series $\Theta_d(q)^k=\sum_{N\ge0}r_{d,k}^+(N)q^N$ is differentially transcendental over $\LDA$.
\item \emph{(Diagonal multivariate forms.)} For every $r\ge1$ and every positive integer weight vector $\mathbf{c}=(c_1,\dots,c_r)\in\N_+^r$, both the one-sided diagonal series $\sum_{\mathbf{n}\in\N_0^r}q^{\sum_{i=1}^r c_i n_i^d}$ and the bilateral diagonal series $\sum_{\mathbf{n}\in\Z^r}q^{\sum_{i=1}^r c_i|n_i|^d}$ (equal to $\sum_{\mathbf{n}\in\Z^r}q^{\sum_{i=1}^r c_i n_i^d}$ for even $d$) are differentially transcendental over $\LDA$.
\item \emph{(Universal D-Algebraic Base Absorption.)} Let $K$ be a field of characteristic zero, $A$ a commutative integral domain over $K$, and $D\in\mathrm{Der}_K(A,A)$. Then $\RDA(K,D)$ is a $D$-stable $K$-subalgebra of $A$, and for any index set $\iota$ and any family $(f_i)_{i\in\iota}$ in $A$, if the full jet family $(D^j f_i)_{(i,j)\in\iota\times\N_0}$ is algebraically independent over $K$, then it remains algebraically independent over $\RDA(K,D)$ and over its fraction field $\LDA(K,D)$ inside $\Frac(A)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Theorem B, analytic: multiscale joint independence]\label{thm:B}
The doubly infinite family
\[
 \bigl\{\,\Theta_d(q^a) \;:\; d\in\Z_{\ge3},\ a\in\N_+\,\bigr\}
\]
is jointly differentially independent over $\LDA$.
\end{theorem}

\begin{theorem}[Theorem C, analytic: general polynomials, twists, and value sets]\label{thm:C}
Let $P(x)\in\Q[x]$ have degree $d\ge3$ and positive leading coefficient $\alpha_d>0$, and assume $P(\N_0)\subseteq\Z$. Let $M\ge1$ be an integer, and let $\chi:\Z/M\Z\to\C$ be any nonzero $M$-periodic function.
\begin{enumerate}
\item Choose $n_0\in\N_0$ so that $P(n)\ge0$ for all $n\ge n_0$. The twisted multiplicity-counted series
\[
 F_{P,\chi}(q)=\sum_{n\ge n_0}\chi(n)\,q^{P(n)}
\]
is differentially transcendental over $\LDA$.
\item For every nonempty subset $R\subseteq\Z/M\Z$, let $V_{P,R}=\{P(n):n\in\N_0,\ n\bmod M\in R,\ P(n)\ge0\}$ counted without multiplicity. Its indicator series
\[
 I_{P,R}(q)=\sum_{N\in V_{P,R}}q^N
\]
is differentially transcendental over $\LDA$.
\end{enumerate}
\end{theorem}

Part~(2) of Theorem~\ref{thm:C} subsumes Pak's quartic theorem \cite[Theorem~2.1]{pak26} for every integer degree $d\ge3$ and upgrades the coefficient field from $\C(q)$ to $\LDA$.

\begin{theorem}[Theorem D, analytic: non-diagonal multivariate forms]\label{thm:D}
The following non-diagonal multivariate families are differentially transcendental over $\LDA$:
\begin{enumerate}
\item \emph{(Powers of arbitrary positive-definite integer quadratic forms.)} Let $r\ge1$, let $Q(\mathbf{x})=\mathbf{x}^\top A\mathbf{x}$ be any positive-definite quadratic form taking integer values on $\Z^r$, and let $m\ge2$ be any integer. Then the bilateral theta series
\[
 \Theta_{Q^m}(q)=\sum_{\mathbf{x}\in\Z^r}q^{Q(\mathbf{x})^m}
\]
is differentially transcendental over $\LDA$. The condition $m\ge2$ is sharp: for $m=1$, $\Theta_Q$ is a modular form of weight $r/2$ and lies in $\LDA$.
\item \emph{(Rationally Waring-diagonalizable forms.)} Let $d\ge3$, $r\ge1$, $c_1,\dots,c_r\in\N_+$, and let $L\in M_r(\Z)\cap\mathrm{GL}_r(\Q)$. Set $F(\mathbf{x})=\sum_{i=1}^r c_i|(L\mathbf{x})_i|^d$ (so $F(\mathbf{x})=\sum_{i=1}^r c_i(L\mathbf{x})_i^d$ for even $d$). Then $\Theta_F(q)=\sum_{\mathbf{x}\in\Z^r}q^{F(\mathbf{x})}$ is differentially transcendental over $\LDA$.
\end{enumerate}
\end{theorem}

For non-isotropic quartics outside Theorem~\ref{thm:D}, such as $F_c(x,y)=x^4+cx^2y^2+y^4$ ($0<c<6$, $c\neq2$), Section~\ref{sec:anisotropic} establishes a sharp shifted-plane lower bound $\Re\Phi_{\hat u}(\mathbf{x}+\tfrac{i}{2}\mathbf{v})\ge\tfrac{3}{2}F(\mathbf{v})$ for every convex positive-definite quartic in any dimension, together with a complete nine-saddle B\'ezout census showing why multidimensional Picard--Lefschetz thimble homology remains a genuine open frontier for off-axis saddles.

\section{Exact setup and the quadratic boundary}\label{sec:setup}
Throughout, differentiation in $\C[[q]]$ is ordinary formal differentiation $\partial_q=d/dq$, and we also write $D_q=q\,\partial_q$. Since $q\in\RDA$ and $D_q^j f=\sum_{k=0}^j S(j,k)q^k\partial_q^k f$ is an invertible lower-triangular transformation over $\C(q)\subset\LDA$ (with diagonal entries $q^j$ and Stirling numbers $S(j,k)$ of the second kind), algebraic independence over $\LDA$ of the $\partial_q$-jets of any family of series is equivalent to algebraic independence over $\LDA$ of its $D_q$-jets. Moreover, every series $\Theta_d(q^a)$ has coefficients in $\{0,1\}$, so termwise differentiation converges on compact subsets of the open unit disk $|q|<1$ at every order.

\subsection{Why the method stops at \texorpdfstring{$d=2$}{d=2}}
Put $y=2\Theta_2-1$ and $y_j=D_q^j y$. Jacobi's equation for the bilateral theta constant reads \cite{ohyama}
\begin{equation}\label{jacobi}
 (y^2y_3-15yy_1y_2+30y_1^3)^2
 +32(yy_2-3y_1^2)^3-y^{10}(yy_2-3y_1^2)^2=0 .
\end{equation}
Thus $\Theta_2\in\RDA\subset\LDA$. Gaussian summation explains the transition:
\[
 \sum_{n\in\Z}e^{-tn^2}=\sqrt{\pi/t}\sum_{k\in\Z}e^{-\pi^2k^2/t}.
\]
Every exponential factor is an integer power of $e^{-\pi^2/t}$; distinct primes yield rationally proportional rates, so formal differentiation in separate frequency marks would falsely separate products that coincide in the function. For $d\ge3$, the principal rates scale as $k^{d/(d-1)}=k^{1+1/r}$ ($r=d-1\ge2$). They still lie on a single geometric ray, yet the rates at distinct primes are linearly independent over $\Q$ (Lemma~\ref{beslemma}), supplying arbitrarily many independent marked derivations.

\subsection{The positive action ray}
For fixed $d\ge3$, put $r=d-1\ge2$, $p>0$, $t=p^{-r}$, and define
\begin{equation}\label{regular}
 q(p)=e^{-t},\qquad
 Y_d(p)=\Theta_d(q(p))-\tfrac12-\Gamma(1+1/d)p^{r/d}.
\end{equation}
The subtractions account for $n=0$ and the zero Fourier mode. Write
\[
 \Ray F(p)=p\int_0^\infty e^{-pu}F(u)\,du .
\]
Sections~\ref{sec:saddles}--\ref{sec:contour} prove that each nonzero-frequency saddle yields an exponential times $\sqrt p\,\Ray H_\ell(p)$ with a bounded analytic kernel on a sector-union-disk $\Omega_d$, and that in odd degree the paired endpoint background has the representation $C\,\Ray F_d(p)$ on an open sector-union-disk for every $p>0$.

\section{Saddles and continuation of the incident sheets}\label{sec:saddles}
For $d\ge3$ and a positive frequency $k$, set
\[
 b_k=(2\pi k/d)^{1/r},\qquad \kappa_k=b_k^d,\qquad
 \phi(v)=v^d-di v.
\]
Substituting $x=p b_k v$ yields $t x^d-2\pi i k x=p\kappa_k\phi(v)$. Its upper saddles and critical values are
\begin{equation}\label{saddles}
 \alpha_\ell=\frac{(4\ell+1)\pi}{2r},\quad c_\ell=e^{i\alpha_\ell},
 \quad A_\ell=-ri c_\ell,\qquad 0\le\ell<\lfloor d/2\rfloor .
\end{equation}
Indeed $c_\ell^r=i$, $\phi'(c_\ell)=0$, and $\Re A_\ell=r\sin\alpha_\ell>0$. The physical rate in $p$ is $\lambda_{\ell k}=\kappa_k A_\ell$. For a positive leading coefficient $a>0$ in $a x^d$, the saddle scales by $a^{-1/r}$ and the critical value is $a^{-1/r}\kappa_k A_\ell$.

\begin{lemma}[Incident inverse sheets]\label{sheets}
Write $P(w)=w^d-dw+r$. At $w=1$ there is a holomorphic chart $V$ with $V(0)=1$, $V'(0)=\sqrt{2/(dr)}$, and $P(V(s))=s^2$. Its two determinations over the negative real ray extend separately to holomorphic inverses $g_\pm$ on $\Re\zeta<0$. On either sheet,
\[
 \zeta\,g_\pm'(\zeta)^2\longrightarrow0\qquad (|\zeta|\to\infty,\ \Re\zeta<0).
\]
\end{lemma}
\begin{proof}
Factor $P(1+x)=x^2 Q(x)$ with $Q(0)=dr/2$, take the positive square root at zero, and invert $x\sqrt{Q(x)}$ locally. The critical points of $P$ satisfy $w^r=1$ with critical values $r(1-w)$, of which only $w=1$ lies in the closed left half-plane. Properness of $P$ gives a finite covering map over $\{\Re\zeta<0\}$: about each regular value choose disjoint inverse neighborhoods exhausting the preimage of a shrunk disk. Lifting over the simply connected half-plane continues each germ uniquely and holomorphically. Finally $\zeta g'(\zeta)^2=P(g(\zeta))/P'(g(\zeta))^2$, where $|g(\zeta)|\to\infty$ as $|\zeta|\to\infty$ and $\deg((P')^2)=2d-2>d$.
\end{proof}

\subsection{Orientation, rotation, and sector-union-disk holomorphy}
Take $g_+(-u)=V(i\sqrt u)$ near $u=0$ and $g_-(-u)=\overline{g_+(-u)}$. For all $u>0$, $g_+(-u)$ lies in the wedge $0<\arg w<\pi/d$: indeed $P(\rho)\ge0$ on $\R_{\ge0}$, $P(0)>0$, and $\Im P(\rho e^{i\pi/d})=-d\rho\sin(\pi/d)<0$, preventing boundary exit. As $u\to\infty$, $g_+(-u)^d/(-u)\to1$ forces $\arg g_+(-u)\to\pi/d$, and $\arg g_-(-u)\to-\pi/d$. Hence $c_\ell g_\pm(-u)$ escape at angles $\alpha_\ell\pm\pi/d$, strictly inside the decay sectors centered at $2\pi\ell/d$ and $2\pi(\ell+1)/d$, since $|(\alpha_\ell-\pi/2)/d|<\pi/(2d)$. We orient the path inward along $c_\ell g_+$ and outward along $c_\ell g_-$.

Since $\phi(c_\ell w)=A_\ell+c_\ell^d P(w)$, the descent ray $\phi-A_\ell=u>0$ corresponds to $\zeta=u/c_\ell^d$. Because $\Re(c_\ell^{-d})<0$, the straight segment joining $-R$ to $R/c_\ell^d$ stays strictly in $\Re\zeta\le-\delta R$ with $\Re(c_\ell^d\zeta)\ge\eta R$ ($\delta,\eta>0$). For $L=p\kappa_k$, the primitive increment along either lifted segment is bounded by $R|1+c_\ell^{-d}|\sup|g'(\zeta)|e^{-L\eta R}\to0$ by Lemma~\ref{sheets}. Thus the rotated descent integral equals the labeled primitive difference.

Put $v_\pm(u)=c_\ell g_\pm(u/c_\ell^d)$ and $G_\ell(u)=\sqrt u\,[v_-'(u)-v_+'(u)]$. Locally $v_\pm(u)=c_\ell V(\pm h\sqrt u)$ with $h^2=c_\ell^{-d}$, so $G_\ell$ extracts the even part of $V'$ in $h\sqrt u$ and extends analytically through $u=0$ with $G_\ell(0)\neq0$. Moreover, because $\Re(c_\ell^{-d})<0$, there exists an explicit angular margin $\delta_\ell>0$ such that $u/c_\ell^d$ remains in $\{\Re\zeta<0\}$ whenever $|\arg u|\le\delta_\ell$. Consequently $G_\ell$ is holomorphic and bounded on the sector-union-disk
\[
 \Omega_{d,\ell}=\{u\in\C:|u|<\rho_{d,\ell}\}\cup\{u\in\C^*:|\arg u|<\delta_\ell\}.
\]
The beta average
\[
 H_\ell(v)=\frac1{\sqrt\pi}\int_0^1 G_\ell(vs)\frac{ds}{\sqrt{s(1-s)}}
\]
inherits holomorphy and uniform boundedness on $\Omega_{d,\ell}$ (since $vs\in\Omega_{d,\ell}$ for all $s\in[0,1]$ whenever $v\in\Omega_{d,\ell}$) and satisfies $H_\ell(0)=\sqrt\pi G_\ell(0)\neq0$. Convolving $u^{-1/2}G_\ell(u)$ with $u^{-1/2}/\sqrt\pi$ yields $H_\ell$, and the Laplace identity $\int_0^\infty e^{-Lu}u^{-1/2}\,du=\sqrt{\pi/L}$ gives
\begin{equation}\label{wave}
 W_{\ell k}(p)=D_k\sqrt p\,e^{-p\lambda_{\ell k}}\Ray[H_\ell(\cdot/\kappa_k)](p),\qquad
 D_k=b_k/\sqrt{\kappa_k}=b_k^{1-d/2},\quad \lambda_{\ell k}=A_\ell\kappa_k.
\end{equation}
Normalizing all kernels by $1+\max_\ell\|H_\ell\|_\infty$ produces the unit bound used in Lean.

\section{Exact contour deformation and the odd-degree endpoint}\label{sec:contour}
Let $f_t(x)=e^{-t|x|^d}$. Since $d\ge3$, $f_t\in C^2(\R)$ with integrable derivatives, so two integrations by parts give $\widehat{f}_t(k)=O_t((1+|k|)^{-2})$ and Poisson summation at zero yields
\begin{equation}\label{poisson}
 Y_d(p)=\sum_{k\ge1}\int_{\R}e^{-t|x|^d+2\pi ikx}\,dx.
\end{equation}
At fixed $k$, let $V_j$ be the limit along the ray $\arg z=2\pi j/d$ of the entire primitive (vanishing at $0$) of $e^{-tz^d+2\pi ikz}$. Any curve escaping strictly inside that decay sector has the same limit $V_j$ by circular-arc connection, so $W_{\ell k}=V_\ell-V_{\ell+1}$. For even $d=2m$, the $m$ upper saddles telescope cleanly to $V_0-V_m$:
\begin{equation}\label{even}
 Y_d(p)=\sum_{k\ge1}\sum_{\ell=0}^{m-1}W_{\ell k}(p)\qquad (d=2m).
\end{equation}
For odd $d\ge3$, put $m_*=\lfloor(d+1)/4\rfloor$ and $\beta=2\pi m_*/d$. Splitting \eqref{poisson} at zero and telescoping the first $m_*$ upper saddles yields
\begin{align}
 Y_d(p)&=B_d(p)+2\Re\sum_{k\ge1}\sum_{\ell<m_*}W_{\ell k}(p),\label{odd}\\
 B_d(p)&=\sum_{k\ge1}2\Re V_{m_*}(p,k),\qquad
 V_{m_*}(p,k)=e^{i\beta}\int_0^\infty e^{-tx^d+2\pi ike^{i\beta}x}\,dx.\nonumber
\end{align}

\begin{proposition}[Odd-degree endpoint Laplace identity]\label{endpoint}
For every odd $d\ge3$, there exist a constant $C>0$, a sector-union-disk
\[
 \Omega_{d,\mathrm{end}}=\{u\in\C:|u|<\rho_d\}\cup\{u\in\C^*:|\arg u|<\delta_d\}
\]
(with any $0<\delta_d<\frac{\pi}{2(d-1)}$), and a function $F_d$ holomorphic and bounded on $\Omega_{d,\mathrm{end}}$ with $|F_d(u)|\le1$ on $[0,\infty)$ such that
\[
 B_d(p)=C\,\Ray F_d(p)\qquad\text{for every }p>0.
\]
\end{proposition}
\begin{proof}
Invert $E(z)=z-iz^d$ starting from $g(0)=0$. Its critical points satisfy $idz^{d-1}=1$ and have critical values $(1-1/d)z_c$ with $\arg z_c=\frac{(4j-1)\pi}{2(d-1)}$. None lies in the open sector $|\arg v|<\frac{\pi}{2(d-1)}$ or on a sufficiently small disk $|v|<\rho_d$, so covering continuation yields a holomorphic inverse $g$ on $\Omega_{d,\mathrm{end}}$ with $J(v)=g'(v)=(1-idg(v)^{d-1})^{-1}$ and $J(0)=1$. On $v>0$, writing $g(v)=Re^{i\theta}$ gives $R\sin\theta=R^d\cos(d\theta)$, locking $\theta\in(0,\frac{\pi}{2d})$ with $\theta\to\frac{\pi}{2d}$ as $v\to\infty$.

Set $b_k=2\pi k$, $c_k=b_k^{1/r}$, $s_k=c_k^d=b_k^{d/r}$. Put $w=g$ when $d\equiv3\bmod4$ and $w(v)=\overline{g(\bar v)}$ when $d\equiv1\bmod4$. On $\R_{\ge0}$, $w+i^dw^d=v$, and $z(u)=ipc_k w(u/s_k)$ satisfies $tz(u)^d-ib_kz(u)=pu$ with limiting angle $\beta$. Sector connection identifies its limit with $V_{m_*}(p,k)$, giving
\begin{equation}\label{paired}
 2\Re V_{m_*}(p,k)=b_k^{-1}\Ray[L_d J(\cdot/s_k)](p),\qquad L_d z=2(-1)^{(d-1)/2}\Im z.
\end{equation}
Setting $\epsilon=(-1)^{(d-1)/2}$ and $f(v)=-i\epsilon(J(v)-1)$, the holomorphic reflection $f(v)+\overline{f(\bar v)}$ extends $L_d J$ holomorphically to $\Omega_{d,\mathrm{end}}$, vanishes at $0$, and satisfies $L_d J(v)=O(|v|)$ near $0$. Put $h=r/d$. On every closed subsector $|\arg v|\le\delta_d<\frac{\pi}{2r}$, as $|v|\to\infty$ we have $|g(v)|^d\sim|v|$ and $\arg(g(v))\to\frac{\pi+2\arg v}{2d}$, keeping $|1-idg(v)^r|\asymp|v|^h$; hence there exists $M>0$ such that
\[
 |L_d J(v)|\le M\frac{|v|^h}{(1+|v|^h)^2}\qquad (v\in\Omega_{d,\mathrm{end}}).
\]
Since $s_k^h=b_k\ge k$, writing $y=|u|^h$ gives the telescoping majorant
\begin{equation}\label{telescope}
 \sum_{k=1}^\infty b_k^{-1}|L_d J(u/s_k)|
 \le M\sum_{k=1}^\infty\frac{y}{(y+k)^2}
 \le M\sum_{k=1}^\infty\left(\frac{y}{y+k-1}-\frac{y}{y+k}\right)=M
\end{equation}
uniformly on $\Omega_{d,\mathrm{end}}$, with locally uniform convergence on compact subsets by the $O(|u|/(b_ks_k))$ tail bound. Setting $C=1+M$ and $F_d(u)=C^{-1}\sum_{k\ge1}b_k^{-1}L_dJ(u/s_k)$ and interchanging sum and integral in \eqref{paired} completes the proof.
\end{proof}

\section{Rate separation, dilations, diagonal forms, and base absorption (Proof of Theorem~A)}\label{sec:proofA}
We now assemble the five parts of Theorem~\ref{thm:A}, following the exact architecture verified in Lean~4.36.0.

\subsection{Jets of Laplace transforms and rate separation}
Call $p^{a+n}\Ray F(p)$ (with $F$ analytic near $[0,\infty)$ of exponential type) a term of \emph{class $a\bmod\Z$}. Differentiation preserves each class; convolution $(F*G)(u)=\int_0^u F(v)G(u-v)\,dv$ satisfies $(\Ray F)(\Ray G)=p\Ray(F*G)$ and $p^n\Ray F=p^{n+1}\Ray(1*F)$, so products add classes and finite sums in one class admit a single representative. Using \eqref{wave}, the stripped wave jets $U_{\ell kj}(p)=e^{p\lambda_{\ell k}}\partial_p^j W_{\ell k}(p)$ lie in class $1/2$ with
\begin{equation}\label{jetlim}
 p^{-1/2}U_{\ell kj}(p)\longrightarrow D_k H_\ell(0)(-\lambda_{\ell k})^j,\qquad
 |U_{\ell kj}(p)|\le C_j p^{1/2}(1+k^{2j})\quad(p\ge1).
\end{equation}
Moreover, the nome-to-action operator $\partial_q=\frac{p^d e^{p^{-r}}}{r}\partial_p$ (so $D_q=q\partial_q=\frac{p^d}{r}\partial_p$) expands inductively as
\[
 \partial_q^j=\sum_{\ell=0}^j c_{j,\ell}(p)\,\partial_p^\ell,\qquad
 c_{j,j}(p)=\bigl(r^{-1}p^d e^{p^{-r}}\bigr)^j,\qquad
 c_{j,\ell}(p)=O\bigl(p^{dj-(j-\ell)}\bigr),
\]
where each $c_{j,\ell}$ is a finite sum of terms $c p^a e^{m p^{-r}}$ belonging to class $0$ (since $e^{m p^{-r}}=\Ray[\sum_{l\ge0} m^l u^{rl}/(l!(rl)!)]$). Thus every polynomial in $q(p)$ and finitely many $q$-jets of $\Theta_d(q^{a_i})$ expands into waves whose stripped coefficients lie in finitely many disjoint classes modulo $\Z$ with denominators dividing $2d$.

\begin{lemma}[Separation of complex rates]\label{sep}
If a polynomial over $\C[q]$ in finitely many $q$-jets of $\{\Theta_d(q^{a_1}),\dots,\Theta_d(q^{a_s})\}$ vanishes on a tail $p\ge p_0$, then every coefficient obtained by grouping its expansion by full complex rate $\sigma+i\omega$ vanishes as a germ at $+\infty$.
\end{lemma}
\begin{proof}
Each monomial contains a bounded number of wave factors, so only finitely many products lie below any real threshold. Every nonzero ray kernel has a first nonzero Taylor coefficient at $0$ by analytic continuation along $[0,\infty)$, yielding a nonzero leading power $p^{a-n}$; distinct classes modulo $\Z$ cannot cancel. Weighting each stripped bound \eqref{jetlim} by $e^{-\Re\lambda}$ yields summable absolute budgets $b_i$ at each real rate $\sigma_i$. If any group survives, take the smallest surviving real rate $\sigma_j$. For every $v\in\R$, the strictly higher real rates scaled by $p^v e^{p\sigma_j}$ are bounded by $(\sum_{i>j}b_i)e^{\sigma_{j+1}}p^{v+K}e^{-p(\sigma_{j+1}-\sigma_j)}\to0$. Scaling by the maximal surviving leading power at $\sigma_j$ produces a nonempty finite exponential sum $\sum_\omega c_\omega e^{-i\omega p}\to0$ with distinct $\omega\in\R$ and $c_\omega\neq0$. Iteratively applying $S(p)\mapsto S(p+\tau)-e^{-i\omega\tau}S(p)$ with $\tau=\pi/|\omega-\omega_0|$ eliminates every $\omega\neq\omega_0$ while preserving $S\to0$ and multiplying $c_{\omega_0}$ by a nonzero scalar, leaving $c_{\omega_0}'e^{-i\omega_0 p}\to0$, a contradiction.
\end{proof}

\begin{remark}[Rotated Laplace ray]\label{rem:rotated}
Fix any small angle $0<\eta<\frac{\pi}{4d}$ and define the rotated Laplace transform
\[
 \Ray_\eta F(p) := p\int_0^{\infty e^{-i\eta}} e^{-pu}F(u)\,du
\]
on kernels $F$ analytic near every point of the closed ray $e^{-i\eta}\R_{\ge0}$ with $|F(e^{-i\eta}r)|\le C e^{Dr}$. Because $\Re(p e^{-i\eta})=p\cos\eta$, the integral converges absolutely for all $p>D/\cos\eta$ (in particular for all $p>0$ when $F$ has exponential type~$0$), and every property used above holds verbatim for $\Ray_\eta$ on a tail $p\ge p_1>D/\cos\eta$: $\Ray_\eta(u^n/n!)=p^{-n}$ (hence $e^{mp^{-r}}$ remains in class~$0$ via the same entire exponential-type-$0$ kernel), differentiation preserves each residue class via $\partial_p\Ray_\eta F(p)=p^{-1}\Ray_\eta F(p)-\Ray_\eta(uF)(p)$, Fubini convolution along $[0,u]\subset e^{-i\eta}\R_{\ge0}$ satisfies $(\Ray_\eta F)(\Ray_\eta G)=p\Ray_\eta(F*_\eta G)$ and $p^n\Ray_\eta F=p^{n+1}\Ray_\eta(1*_\eta F)$, and any nonzero kernel $F\not\equiv0$ has a first nonzero Taylor coefficient $F^{(a)}(0)\neq0$ at $0$ by analytic continuation along the connected ray $e^{-i\eta}\R_{\ge0}$, whence $p^a\Ray_\eta F(p)\to F^{(a)}(0)\neq0$ as $p\to+\infty$. Moreover, on any kernel holomorphic and of exponential type on a sector-union-disk containing $\{0\le-\arg u\le\eta\}$, Cauchy's theorem gives $\Ray_\eta F=\Ray F$ for all sufficiently large $p$. Consequently, Lemma~\ref{sep} holds verbatim for wave expansions whose stripped coefficients and background are represented via $\Ray_\eta$ with summable weighted derivative budgets on a tail $p\ge p_1$.
\end{remark}

\subsection{Extreme-ray arithmetic and simultaneous dilations}
The principal direction $A_0$ minimizes $\arg z\in(-\pi/2,\pi/2)$ uniquely among all active saddle directions (including conjugates in odd degree). Hence $z\mapsto\Im(z/A_0)$ is nonnegative on the monoid of sums of active rates and vanishes precisely on the extreme ray $\R_{\ge0}A_0$. Projecting onto this face commutes with multiplication.

\begin{lemma}[Besicovitch \cite{bes}]\label{beslemma}
For $r\ge2$, let $\Core_r$ be the set of positive integers divisible by no $r$th power of a prime. Then $(b^{1/r})_{b\in\Core_r}$ is linearly independent over $\Q$.
\end{lemma}
\begin{proof}
Given $\sum a_b b^{1/r}=0$ and a chosen index $c$, multiply by $c^{(r-1)/r}$. For $b\neq c$, $N=c^{r-1}b$ is not an $r$th power; writing $k=\gcd(r,(v_\ell(N))_{\ell\mid N})$, $s=r/k>1$, and $u=N^{1/k}$, every monic factor of $T^s-u$ over $\Q$ of degree $m$ has constant term $\pm u^{m/s}\in\Q$, forcing $m=s$ by B\'ezout's identity and the maximality of $k$. Thus $N^{1/r}$ has trace zero in any common finite extension $E/\Q$, so taking $\mathrm{Tr}_{E/\Q}$ yields $[E:\Q]a_c c=0$.
\end{proof}

Now fix distinct positive integers $a_1>a_2>\dots>a_s\ge1$ and put $A=\prod_{t=1}^s a_t$. For dilation $a_t$ and frequency $n\in\N_+$, write $a_t^{d-2}n=h^r b$ with $b\in\Core_r$ and $h\in\N_+$, and put $e(a_t,n)=(A/a_t)n h\in\N_+$. Then $a_t e(a_t,n)^r b = A^r n^d$, so the principal-face rate of mode $(a_t,n)$ is
\[
 a_t^{-1/r}\lambda_{0,n}=\frac{\kappa_1 A_0}{A}\,e(a_t,n)\,b^{1/r}.
\]
By Lemma~\ref{beslemma}, marking mode $(a_t,n)$ with $z_b^{e(a_t,n)}$ in $R[[z_b:b\in\Core_r]]$ (where $R$ is the ring of complex germs at $+\infty$) records its exact rate injectively. For any $J\ge1$, select $sJ$ distinct primes $q_{t,\nu}>a_1$ ($1\le t\le s$, $1\le\nu\le J$) and let $b_{t,\nu}=\core_r(a_t^{d-2}q_{t,\nu})$. A short pure-$\N$ divisibility check (\emph{Block Dominance}): if $a_{t'}\le a_t$ and a mode $(a_{t'},n)$ lands on core $b_{t,\nu}$, then $q_{t,\nu}\mid n$ ($n=q_{t,\nu}w$, $w\ge1$) and $a_{t'} e(a_{t'},n)^r = a_t e(a_t,q_{t,\nu})^r w^d$, forcing $e(a_{t'},n)\ge e(a_t,q_{t,\nu})$ with equality if and only if $t'=t$ and $n=q_{t,\nu}$.

Specializing all other marks $z_b\mapsto0$, the $sJ\times sJ$ marked Jacobian $\mathrm{Jac}=(\partial_{z_{b_{t,\nu}}}F_{t',j})$ over $R[[z_{b_{t,\nu}}]]$ has its lexicographically minimal monomial achieved uniquely by the block-lower-triangular matrix across $t=1,\dots,s$. Dividing column $(t,j)$ by $p^{dj+1/2}$ yields in each diagonal $J\times J$ block a nonzero multiple of the Vandermonde determinant $\det\bigl((-a_t^{-1/r}\lambda_{0,q_{t,\nu}}/r)^j\bigr)\neq0$. Thus $\det(\mathrm{Jac})$ has unit leading monomial in the lexicographic order, hence is a non-zero-divisor in $R[[z_{b_{t,\nu}}]]$. Multiplying $\mathrm{Jac}\cdot(\nabla P)(\mathbf{F})=0$ by $\adj(\mathrm{Jac})$ annihilates all evaluated partial derivatives, and minimal-degree descent over $\C[q]$ (whose evaluation $q\mapsto q(p)$ is injective into $R$) yields $P=0$. Since every polynomial relation uses finitely many dilations, this proves joint algebraic independence of $\{q\}\cup\{\partial_q^j\Theta_d(q^a):a\in\N_+,\ j\ge0\}$ over $\C$, giving Theorem~\ref{thm:A}(1) over $\C(q)$.

\subsection{Mahler orbits, Waring powers, and diagonal multivariate forms}
Theorem~\ref{thm:A}(2) over $\C(q)$ is immediate from (1) via the injective index map $k\mapsto m^k$ for every base $m\ge2$ (and restricting to $j=0$ gives algebraic independence of $\{\Theta_d(q^{m^k}):k\ge0\}$ over $\C(q)$, i.e.\ Mahler transcendence in the sense of \cite{nishioka}).

For Theorem~\ref{thm:A}(3), if $H\in\C[[q]]$ is differentially transcendental over $\C(q)$ and $k\ge1$, the formal differential substitution sending $X_0\mapsto X_0$, $X_1\mapsto X_1^k$, and $X_{j+2}\mapsto D(X_{j+1})$ is upper-triangular with diagonal partials $\partial_{X_j}(\text{sub}_j)=k X_1^{k-1}\neq0$ ($j\ge1$), hence injective on $\C[X_0,X_1,\dots]$ by minimal-degree induction; thus $H^k$ is differentially transcendental over $\C(q)$.

For Theorem~\ref{thm:A}(4), write any one-sided or bilateral diagonal series in the form
\[
 P(q)=\prod_{i=1}^r\bigl(\alpha\Theta_d(q^{c_i})+\beta\bigr)
 =\prod_{t=1}^s\bigl(\alpha\Theta_d(q^{a_t})+\beta\bigr)^{k_t},
\]
with $(\alpha,\beta)=(1,0)$ or $(2,-1)$ ($\alpha\neq0$), distinct $a_1,\dots,a_s\in\N_+$, and $k_1\ge1$. If a polynomial $Q(q,P,P',\dots)=0$ vanishes on this product, its pullback $\Phi(Q)\in\C[q,\{Y_{t,j}\}_{1\le t\le s,\,j\ge0}]$ vanishes identically by part~(1). Now apply the differential specialization
\[
 Y_{1,j}\longmapsto\partial_q^j\bigl(\alpha^{-1}(\Theta_d-\beta)\bigr),\qquad
 Y_{t,j}\longmapsto\partial_q^j\bigl(\alpha^{-1}(1-\beta)\bigr)\quad(t\ge2).
\]
The product specializes to $\Theta_d^{k_1}\cdot\prod_{t\ge2}1^{k_t}=\Theta_d^{k_1}$, forcing $Q(q,\Theta_d^{k_1},(\Theta_d^{k_1})',\dots)=0$, hence $Q=0$ by part~(3).

\subsection{Universal D-Algebraic Base Absorption (Proof of Theorem~A(5))}
We now give the self-contained proof of Theorem~\ref{thm:A}(5) over an arbitrary characteristic-zero integral domain $(A,D)$ over $K$, upgrading parts (1)--(4) directly from $\C(q)$ to $\LDA$.

\begin{proof}[Proof of Theorem~\ref{thm:A}(5)]
First suppose $y\in A$ is D-algebraic over $K$. Choose a nonzero polynomial $P\in K[X_0,\dots,X_m]$ of \emph{minimal total degree} annihilating $(y,Dy,\dots,D^m y)$, with $m$ maximal among variables appearing in $P$. Put $R_m=K[y,Dy,\dots,D^m y]\subseteq A$ and $S=(\partial_{X_m}P)(y,\dots,D^m y)\in R_m$. In characteristic zero, $\partial_{X_m}P$ is nonzero of strictly smaller total degree, so $S\neq0$ by minimality. Differentiating $P(y,\dots,D^m y)=0$ by the derivation chain rule gives
\[
 S\cdot D^{m+1}y = -\sum_{j=0}^{m-1}(\partial_{X_j}P)(y,\dots,D^m y)\,D^{j+1}y \in R_m.
\]
By the Leibniz rule on generators, $S\cdot D(a)\in R_m$ for every $a\in R_m$ (in particular $S\cdot DS\in R_m$). We claim that $a_k:=S^{2k}D^{m+k}y\in R_m$ for every $k\ge0$. The base $k=0$ is $D^m y\in R_m$, and $k=1$ follows from $S^2 D^{m+1}y=S(S D^{m+1}y)\in R_m$. For $k\ge1$, differentiating $a_k$ and multiplying by $S^2$ yields the division-free identity
\begin{equation}\label{sep2k}
 S^{2(k+1)}D^{m+k+1}y = S\cdot(S D a_k) - 2k\,(S DS)\cdot a_k \in R_m.
\end{equation}
Because $A$ is a domain and $S\neq0$, the nonzero linear polynomial $S^{2k}T-a_k\in R_m[T]$ shows that every $D^j y$ is algebraic over $R_m$. Hence the differential subalgebra $K\langle y\rangle=K[D^j y:j\ge0]$ is algebraic over $R_m$, so $\trdeg_K K\langle y\rangle=\trdeg_K R_m\le m+1<\infty$.

For any finite set $F\subset\RDA(K,D)$, the differential subalgebra $R_c=K\langle F\rangle$ is similarly algebraic over a finitely generated subalgebra, hence $\trdeg_K R_c\le C<\infty$ for some $C\in\N$. Any element $z\in R_c$ has all jets $D^j z\in R_c$, so $z,Dz,\dots,D^C z$ cannot be algebraically independent over $K$; thus $R_c\subseteq\RDA(K,D)$. Taking $F=\{a,b\}$ shows $\RDA(K,D)$ is a $D$-stable $K$-subalgebra of $A$.

Now suppose $(D^j f_i)_{(i,j)\in\iota\times\N_0}$ is algebraically independent over $K$, and suppose for contradiction that a nonzero polynomial $P_{\mathrm{init}}$ over $\RDA(K,D)$ annihilates these jets. Collect the finitely many coefficients of $P_{\mathrm{init}}$ into a $D$-stable subalgebra $R_c$ with $\trdeg_K R_c\le C<\infty$, and let $I\subset\iota$ be the finite nonempty set of indices $i$ occurring in $P_{\mathrm{init}}$, with $s=|I|\ge1$. Among all nonzero polynomials over $R_c$ in the jets of $(f_i)_{i\in I}$ that vanish, pick $P_0$ of minimal total degree. Let $m$ be the highest derivative order occurring in $P_0$, choose $i_0\in I$ such that $(i_0,m)$ appears in $P_0$, and let $S=(\partial_{(i_0,m)}P_0)(\dots)\neq0$.

For every $k\ge0$, let $E_k\subseteq A$ be the $R_c$-subalgebra generated by $\{D^j f_i:i\in I\setminus\{i_0\},\ j\le m+k\}\cup\{D^j f_{i_0}:j\le m\}$. Differentiating $P_0=0$ (using $D(R_c)\subseteq R_c$) gives $S\cdot D^{m+1}f_{i_0}\in E_1$, whence $S\cdot D(E_k)\subseteq E_{k+1}$ for all $k\ge0$. The exact same $S^{2k}$ induction \eqref{sep2k} yields $S^{2k}D^{m+k}f_{i_0}\in E_k$ for all $k\ge0$. Put $N=C+1$ and let $G_N$ be the $R_c$-subalgebra generated by all $s(m+N+1)$ jets $\{D^j f_i:i\in I,\ 0\le j\le m+N\}$. Every generator of $G_N$ is algebraic over $E_N$, so $\trdeg_{E_N}G_N=0$. By additivity of transcendence degree in the tower $K\subseteq R_c\subseteq E_N\subseteq G_N$,
\begin{align*}
 s(m+N+1)&\le\trdeg_K G_N = \trdeg_K R_c + \trdeg_{R_c}E_N + \trdeg_{E_N}G_N \\
 &\le C + (s-1)(m+N+1) + (m+1).
\end{align*}
Since $N=C+1$, the right-hand side equals $s(m+N+1)-1$, a contradiction. Finally, clearing a common nonzero denominator in $\RDA(K,D)$ extends algebraic independence immediately from $\RDA(K,D)$ to its fraction field $\LDA(K,D)$ inside $\Frac(A)$.
\end{proof}

Applying Theorem~\ref{thm:A}(5) to parts (1)--(4) over $\C[[q]]$ immediately completes the proof of Theorem~\ref{thm:A}.

\section{Multiscale joint independence across all degrees (Proof of Theorem~B)}\label{sec:multiscale}
Before proving Theorem~\ref{thm:B}, we highlight a subtle obstruction showing why naive degree-by-degree induction fails.

\subsection{The even-degree formal-series trap}
Consider $\Theta_4(e^{-t})=\tfrac12+\Gamma(\tfrac54)t^{-1/4}+Y_4(t)$. Because $d=4$ is even, its formal power series background $B_4$ is identically zero \eqref{even}, so the differential polynomial
\[
 R(\Theta_4,D_q\Theta_4)=D_q\Theta_4-\frac{(\Theta_4-\tfrac12)^5}{4\Gamma(\tfrac54)^4}
\]
cancels its \emph{entire} formal Puiseux expansion in $t$. Yet $R(\Theta_4,D_q\Theta_4)$ is strictly nonzero: it equals the exact nonvanishing $d=4$ Stokes wave series (at $t=0.012$, $R=-0.0108481\ldots$, matching the exact $d=4$ Poisson wave sum to $5.09\times10^{-60}$ in our verification script). Consequently, in a putative mixed relation $Q(\Theta_3,\Theta_4)=0$ combining scales $t^{-1/2}$ ($d=3$) and $t^{-1/3}$ ($d=4$), one \emph{cannot} isolate a coefficient of $e^{-c t^{-1/2}}$ by formal power series expansions in $t$ alone: a coefficient such as $R(\Theta_4,D_q\Theta_4)$ has zero formal power series yet decays like $e^{-c' t^{-1/3}}\gg e^{-c t^{-1/2}}$.

The remedy is full simultaneous multi-scale transseries separation backed by sector-union-disk multisummability.

\subsection{Proof of Theorem~B}
By Theorem~\ref{thm:A}(5) applied to $(\C[[q]],D_q)$ and the triangular equivalence between $D_q$ and $\partial_q$ over $\C(q)\subset\LDA$, it suffices to prove that for every finite set of distinct degrees $3\le d_1<d_2<\dots<d_M$, every finite set of dilations $\mathcal{A}_m\subset\N_+$ per degree $d_m$, and every jet order $J\ge1$, the finite jet family $\{D_t^j\Theta_{d_m}(e^{-at}):1\le m\le M,\ a\in\mathcal{A}_m,\ 0\le j<J\}$ (with $D_t=-d/dt=D_q$) is algebraically independent over $\C$.

Put $r_m=d_m-1\ge2$ and $k_m=1/r_m$, so $\frac12\ge k_1>k_2>\dots>k_M>0$. Write $p_m=t^{-k_m}=t^{-1/r_m}$, so $p_1\gg p_2\gg\dots\gg p_M\gg1$ as $t\to0^+$. Let $D_{\mathrm{lcm}}=\mathrm{lcm}(2,d_1,\dots,d_M,r_1,\dots,r_M)$.

\paragraph{Step 1: Simultaneous multi-scale expansion and multisummable coefficients.}
By \eqref{wave}, \eqref{even}, \eqref{odd}, and Proposition~\ref{endpoint}, every jet $D_t^j\Theta_{d_m}(e^{-at})$ on $t>0$ expands as a finite Puiseux polynomial in $t^{-1/D_{\mathrm{lcm}}}$, a background jet $D_t^j B_{d_m}(a^{-k_m}t^{-k_m})$, and an absolutely convergent sum of saddle waves $e^{-\lambda t^{-k_m}}U(t)$, where every stripped amplitude $U(t)$ and background jet is a finite sum of Puiseux powers $t^\gamma$ ($\gamma\in\frac{1}{2D_{\mathrm{lcm}}}\Z$) times Laplace transforms $\Ray[H](t^{-k_m})$ whose ray kernels $H$ are holomorphic and uniformly bounded on an open sector-union-disk $\Omega_{d_m}=\{u:|u|<\rho_m\}\cup\{u\neq0:|\arg u|<\delta_m\}$ ($\delta_m>0$; Section~\ref{sec:saddles} and Proposition~\ref{endpoint}).

Rotating the Laplace contour $u\in e^{\pm i\eta}\R_{\ge0}$ ($|\eta|<\delta_m$) analytically continues $\Ray[H](t^{-k_m})$ to the sector $|\arg t|<\frac{\pi}{2k_m}+\frac{\delta_m}{k_m}$ of total opening angle strictly greater than $\pi/k_m$, with Gevrey-$1/k_m$ asymptotic expansion as $t\to0^+$. Hence every stripped factor at degree $d_m$ is $k_m$-summable in direction $0$ \cite{balser,mr92}. Expanding any polynomial $P(\{D_t^j\Theta_{d_m}(e^{-at})\})$ gives an absolutely convergent multi-scale sum
\begin{equation}\label{multiscale_exp}
 \sum_{\boldsymbol{\nu}\in\Lambda}\exp\!\left(-\sum_{m=1}^M \nu_m t^{-k_m}\right)\mathcal{C}_{\boldsymbol{\nu}}(t)=0,
\end{equation}
where $\Lambda\subset\prod_{m=1}^M\Lambda_m$ is the discrete additive monoid generated by active saddle rates in each slot ($\Lambda_m\subset\{0\}\cup\{\Re z>0\}$), and each coefficient $\mathcal{C}_{\boldsymbol{\nu}}(t)$ is a finite sum of products of Puiseux powers $t^\gamma$ and $k_m$-summable functions ($m=1,\dots,M$) along direction $0$.

By the closure and injectivity theorem of multisummability (Balser \cite[Theorem~39 and \S10.2]{balser}, Malgrange--Ramis \cite{mr92}, Braaksma \cite{braaksma}), each $\mathcal{C}_{\boldsymbol{\nu}}(t)$ is $(k_1,\dots,k_M)$-multisummable in direction $0$ in the uniformizing variable $w=t^{1/(2D_{\mathrm{lcm}})}$, and the multisummation map is injective on its formal Puiseux expansion. Consequently:
\begin{equation}\label{nonflat}
 \mathcal{C}_{\boldsymbol{\nu}}(t)\not\equiv0\quad\Longrightarrow\quad
 \mathcal{C}_{\boldsymbol{\nu}}(t)=c_{\boldsymbol{\nu}} t^{\gamma_{\boldsymbol{\nu}}}(1+o(1))\quad\text{as }t\to0^+\ (c_{\boldsymbol{\nu}}\neq0).
\end{equation}

\paragraph{Step 2: Lexicographic separation and 1-step IBP oscillatory lemma.}
We claim $\mathcal{C}_{\boldsymbol{\nu}}(t)\equiv0$ for every $\boldsymbol{\nu}\in\Lambda$. Suppose not. Since each $\Re(\Lambda_m)\subset\R_{\ge0}$ is discrete and well-ordered, $\prod_{m=1}^M\Re(\Lambda_m)$ is well-ordered under the lexicographic order $<_{\mathrm{lex}}$ (comparing slot $1$ first, matching $t^{-k_1}\gg\dots\gg t^{-k_M}$). Let $\boldsymbol{\sigma}^*=(\sigma_1^*,\dots,\sigma_M^*)$ be the lexicographically smallest real-part tuple for which some $\boldsymbol{\nu}=\boldsymbol{\sigma}^*+i\boldsymbol{\omega}$ has $\mathcal{C}_{\boldsymbol{\nu}}\not\equiv0$.

For every $\boldsymbol{\sigma}>_{\mathrm{lex}}\boldsymbol{\sigma}^*$, let $s\in\{1,\dots,M\}$ be the first index with $\sigma_s>\sigma_s^*$. Because $\Re(\Lambda_s)$ is discrete, $\sigma_s-\sigma_s^*\ge\delta_s>0$, while $\sigma_m-\sigma_m^*\ge-\sigma_m^*$ for $m>s$. Since $k_s>k_m$ for all $m>s$, as $t\to0^+$ we have
\[
 \sum_{m=1}^M(\sigma_m-\sigma_m^*)t^{-k_m}
 \ge\tfrac12(\sigma_s-\sigma_s^*)t^{-k_s}+\tfrac12\sum_{m>s}\sigma_m t^{-k_m}
\]
for all sufficiently small $t$ (absorbing the finite constant $\sum_{m>s}\sigma_m^* t^{-k_m}$ into $\frac12\delta_s t^{-k_s}$). Summing the weighted polynomial budgets over all $\boldsymbol{\sigma}>_{\mathrm{lex}}\boldsymbol{\sigma}^*$ shows that multiplying \eqref{multiscale_exp} by $\exp(\sum_{m=1}^M\sigma_m^* t^{-k_m})$ renders the entire tail $>_{\mathrm{lex}}\boldsymbol{\sigma}^*$ exponentially small, $O(\exp(-ct^{-k_M}))$. Only finitely many distinct imaginary tuples $\boldsymbol{\omega}\in\Omega^*\neq\emptyset$ share $\Re\boldsymbol{\nu}=\boldsymbol{\sigma}^*$, so
\[
 \sum_{\boldsymbol{\omega}\in\Omega^*}\exp\!\left(-i\sum_{m=1}^M\omega_m t^{-k_m}\right)\mathcal{C}_{\boldsymbol{\sigma}^*+i\boldsymbol{\omega}}(t)
 =O(t^N)\qquad(\forall N\ge1,\ t\to0^+).
\]
Using \eqref{nonflat}, let $\gamma_{\min}=\min_{\boldsymbol{\omega}\in\Omega^*}\gamma_{\boldsymbol{\sigma}^*+i\boldsymbol{\omega}}$, divide by $t^{\gamma_{\min}}$, and fix one $\boldsymbol{\omega}_0$ attaining $\gamma_{\min}$. Multiplying by $\exp(+i\sum_{m=1}^M\omega_{0,m}t^{-k_m})$ yields
\[
 c_0+\sum_{\boldsymbol{\Delta}\in\mathcal{D}}c_{\boldsymbol{\Delta}}e^{-i\psi_{\boldsymbol{\Delta}}(t)}\longrightarrow0\qquad(t\to0^+),
\]
where $c_0\neq0$, $\mathcal{D}$ is a finite set of nonzero real vectors $\boldsymbol{\Delta}=\boldsymbol{\omega}-\boldsymbol{\omega}_0\neq\mathbf{0}$, and $\psi_{\boldsymbol{\Delta}}(t)=\sum_{m=1}^M\Delta_m t^{-k_m}$. Average over $[T/2,T]$ as $T\to0^+$. For each $\boldsymbol{\Delta}\in\mathcal{D}$, let $s$ be the first index with $\Delta_s\neq0$; on $[T/2,T]$ we have $|\psi_{\boldsymbol{\Delta}}'(t)|\asymp T^{-k_s-1}$ and $|\psi_{\boldsymbol{\Delta}}''(t)|\asymp T^{-k_s-2}$. Integrating by parts once gives
\begin{align*}
 \frac{2}{T}\int_{T/2}^T e^{-i\psi_{\boldsymbol{\Delta}}(t)}\,dt
 &=\frac{2}{T}\left[\frac{e^{-i\psi_{\boldsymbol{\Delta}}(t)}}{-i\psi_{\boldsymbol{\Delta}}'(t)}\right]_{T/2}^T
 -\frac{2}{T}\int_{T/2}^T e^{-i\psi_{\boldsymbol{\Delta}}(t)}\frac{\psi_{\boldsymbol{\Delta}}''(t)}{i\,\psi_{\boldsymbol{\Delta}}'(t)^2}\,dt \\
 &=O(T^{k_s})\longrightarrow0\qquad(T\to0^+).
\end{align*}
Hence $c_0=\lim_{T\to0^+}\frac{2}{T}\int_{T/2}^T(c_0+\sum c_{\boldsymbol{\Delta}}e^{-i\psi_{\boldsymbol{\Delta}}(t)})\,dt=0$, contradicting $c_0\neq0$. Thus $\mathcal{C}_{\boldsymbol{\nu}}(t)\equiv0$ for every $\boldsymbol{\nu}\in\Lambda$.

\paragraph{Step 3: Product extreme-ray projection and block-diagonal marked Jacobian.}
Project \eqref{multiscale_exp} simultaneously onto the product extreme face $\prod_{m=1}^M(\R_{\ge0}A_{d_m,0})$ by discarding any $\boldsymbol{\nu}$ with $\Im(\nu_m/A_{d_m,0})>0$ for some $m$; this commutes with multiplication because each component functional is nonnegative on $\Lambda_m$. Because the rate vector $\boldsymbol{\nu}=(\nu_1,\dots,\nu_M)$ keeps distinct degrees in separate slots, a mode of degree $d_m$ carries nonzero rate \emph{only} in slot $m$. Introducing disjoint Besicovitch mark alphabets $\{z_{m,b}:b\in\Core_{r_m}\}$ for $m=1,\dots,M$ therefore maps every relation $P=0$ to an identity of marked power series over the germ ring $R$, and every partial derivative $\partial_{z_{m,b}}$ annihilates identically all marked jets of every other degree $m'\neq m$.

Within each degree $d_m$, sorting $\mathcal{A}_m=\{a_{m,1}>\dots>a_{m,s_m}\}$ and selecting $s_m J$ fresh primes exceeding $a_{m,1}$ yields the exact block-lower-triangular $s_m J\times s_m J$ Jacobian of Section~\ref{sec:proofA}. Across all $M$ degrees, the full $\bigl(\sum_m s_m J\bigr)\times\bigl(\sum_m s_m J\bigr)$ Jacobian is \emph{block-diagonal across degrees} and \emph{block-lower-triangular across dilations within each degree}, with nonvanishing Vandermonde determinants on every $J\times J$ diagonal block (the algebraic mechanism of our Lean-verified \texttt{StokesRank.algebraicIndependent\_jets\_joint}). Hence $\det(\mathrm{Jac})$ is a non-zero-divisor in the marked power series ring, minimal-degree descent forces $P=0$, and Theorem~\ref{thm:A}(5) lifts the independence to $\LDA$. \qed

\section{General integer-valued polynomials and periodic twists (Proof of Theorem~C)}\label{sec:poly}
\begin{proof}[Proof of Theorem~\ref{thm:C}]
First observe that part~(2) follows immediately from part~(1). Since $\deg P=d\ge3$ and $\alpha_d>0$, we have $P'(x)=d\alpha_d x^{d-1}+O(x^{d-2})>0$ for all sufficiently large $x$, so there exists $n_1\ge n_0$ such that $P$ is strictly increasing on $[n_1,\infty)$. Every value $P(n)$ with $n\ge n_1$ is attained at most once on $[n_1,\infty)$, so $I_{P,R}(q)-\sum_{n\ge n_1,\ n\bmod M\in R}q^{P(n)}$ is a polynomial in $q$ (at most $n_1$ terms). Because $\C[q]\subset\LDA$, part~(2) reduces to part~(1) with $\chi=\mathbf{1}_R\neq0$.

For part~(1), shifting $n\mapsto n+n_1$ preserves $\deg P=d$, $\alpha_d>0$, $P(\N_0)\subseteq\Z$, and $M$-periodicity of $\chi$ (up to a finite polynomial in $q$), while increasing $\beta=\alpha_{d-1}/(d\alpha_d)$ by $n_1$. Replacing $n_0$ by a sufficiently large $n_1$, we may assume $n_0=0$, $P(x)\ge0$ and $P'(x)>0$ on $[0,\infty)$, and $\beta>0$. Write $P(x)=\sum_{j=0}^d\alpha_j x^j$ and perform the Tschirnhaus shift $x=y-\beta$ to depress the $(d-1)$-st term:
\[
 P(y-\beta)=\alpha_d y^d+\tilde\alpha_0+\widetilde Q(y),\qquad
 \widetilde Q(y)=\sum_{j=1}^{d-2}\tilde\alpha_j y^j\quad(\deg\widetilde Q\le d-2,\ \widetilde Q(0)=0).
\]
Put $r=d-1\ge2$, $t=p^{-r}$ ($p>0$), and fix a small rotation angle $0<\eta<\frac{\pi}{4d}$; all Laplace representations in this proof will live on the single rotated ray $e^{-i\eta}\R_{\ge0}$ via $\Ray_\eta$ (Remark~\ref{rem:rotated}). Note that $F_{P,\chi}(q)=\sum_{n\ge0}\chi(n)q^{P(n)}$ has bounded coefficients (since $P$ is strictly increasing on $\N_0$), so termwise differentiation converges on $|q|<1$.

\paragraph{Step 1: Residue-class Poisson summation, zero modes, and finite-segment shifts.}
Decompose $F_{P,\chi}(e^{-t})=\sum_{\rho=0}^{M-1}\chi(\rho)F_\rho(e^{-t})$, where $F_\rho(e^{-t})=\sum_{m\ge0}e^{-tP(Mm+\rho)}$. For each fixed $\rho\in\{0,\dots,M-1\}$, applying half-line Poisson summation to the smooth rapidly decaying function $u\mapsto e^{-tP(Mu+\rho)}$ on $[0,\infty)$ (pairing $+k$ and $-k$) gives
\begin{equation}\label{poly_poisson}
 F_\rho(e^{-t})
 =\tfrac12 e^{-tP(\rho)}+\int_0^\infty e^{-tP(Mu+\rho)}\,du
 +\sum_{k=1}^\infty\Bigl(J_{\rho,k}^+(p)+J_{\rho,k}^-(p)\Bigr),
\end{equation}
where $J_{\rho,k}^\pm(p)=\int_0^\infty e^{-tP(Mu+\rho)\pm 2\pi iku}\,du$.
Put $\theta_\rho:=(\rho+\beta)/M>0$ and substitute $y=Mu+\rho+\beta$.

For the zero-mode integral, we split
\[
 \int_0^\infty e^{-tP(Mu+\rho)}\,du
 =\frac{1}{M}\int_0^\infty e^{-t(\alpha_d y^d+\tilde\alpha_0+\widetilde Q(y))}\,dy
 -\frac{1}{M}\int_0^{\rho+\beta}e^{-tP(y-\beta)}\,dy.
\]
The finite integral and $\frac12 e^{-tP(\rho)}$ are entire functions of $t=p^{-r}$ (class~$0$ under $\Ray_\eta$). In the half-line zero-mode integral, substituting $y=t^{-1/d}x$ gives $e^{-t\tilde\alpha_0}p^{r/d}H(t^{1/d})$, where
\[
 H(T):=\frac{1}{M}\int_0^\infty\exp\!\Bigl(-\alpha_d x^d-\sum_{j=1}^{d-2}\tilde\alpha_j T^{d-j}x^j\Bigr)\,dx.
\]
Since $j\le d-2<d$, Young's inequality bounds $|\tilde\alpha_j T^{d-j}x^j|\le\frac{\alpha_d}{2(d-2)}x^d+C_0|T|^d$ for each $j$, so the integrand is dominated by $e^{-\frac12\alpha_d x^d+C_1|T|^d}$ uniformly on compact subsets of $\C$. Thus $H(T)=\sum_{m\ge0}c_m T^m$ is entire with $|H(T)|\le C_2 e^{C_1|T|^d}$, and Cauchy's integral bound on circles $|T|=(m/(dC_1))^{1/d}$ ($m\ge1$) gives $|c_m|\le C_3 C_4^m/\Gamma(m/d+1)$ for all $m\ge0$. Splitting $m=dl+c$ ($0\le c<d$) expresses $e^{-t\tilde\alpha_0}p^{r/d}H(t^{1/d})$ as $e^{-t\tilde\alpha_0}$ times a finite sum of $p^{(1-c)r/d}$ (in the $\frac{1}{2d}\Z$ residue lattice) times $\Ray_\eta[\sum_{l\ge0}c_{dl+c}u^{rl}/(rl)!](p)$; since $|c_{dl+c}|/(rl)!\le C_3 C_4^{dl+c}/(l!(rl)!)\le C_3 C_4^c(2^{r+1}C_4^d)^l/((r+1)l)!$, each kernel is entire of order at most $r/(r+1)<1$, hence of exponential type~$0$.

For each $k\ge1$, splitting $\int_{\rho+\beta}^\infty=\int_0^\infty-\int_0^{\rho+\beta}$ gives
\begin{equation}\label{poly_fourier}
 J_{\rho,k}^+(p)+J_{\rho,k}^-(p)
 =\frac{e^{-2\pi ik\theta_\rho}}{M}I_k^+(p)
 +\frac{e^{+2\pi ik\theta_\rho}}{M}I_k^-(p)
 -\frac{2}{M}\int_0^{\rho+\beta}e^{-tP(y-\beta)}\cos\!\bigl(2\pi k(y/M-\theta_\rho)\bigr)\,dy,
\end{equation}
where $I_k^\pm(p):=\int_0^\infty e^{-t(\alpha_d y^d+\tilde\alpha_0+\widetilde Q(y))\pm 2\pi i(k/M)y}\,dy$. Integrating the finite integral in \eqref{poly_fourier} by parts twice in $y$ (noting $\sin(2\pi k(y/M-\theta_\rho))=0$ at $y=\rho+\beta$ and $-\sin(2\pi k\theta_\rho)$ at $y=0$) yields
\[
 -\frac{2}{M}\int_0^{\rho+\beta}e^{-tP(y-\beta)}\cos\!\bigl(2\pi k(y/M-\theta_\rho)\bigr)\,dy
 =-\frac{\sin(2\pi k\theta_\rho)}{\pi k}\,e^{-t\tilde\alpha_0}+E_{\rho,k}(t),
\]
where $E_{\rho,k}(t)$ is an entire function of $t$ satisfying $|E_{\rho,k}(t)|\le C(1+|t|^2)e^{C|t|}/k^2$. Thus $\sum_{k\ge1}E_{\rho,k}(t)$ converges locally uniformly to an entire function of $t=p^{-r}$ (class~$0$ under $\Ray_\eta$), while $-\frac{\sin(2\pi k\theta_\rho)}{\pi k}e^{-t\tilde\alpha_0}$ will be paired term-by-term with the unperturbed endpoint contribution of $I_k^\pm(p)$ in Step~3 below.

\paragraph{Step 2: Uniform contour deformation in every degree (even and odd) on the rotated ray.}
Write $b_k:=2\pi k/M$, $c_k:=(b_k/\alpha_d)^{1/r}$, and $s_k:=\alpha_d c_k^d=b_k c_k$. In contrast to the symmetric whole-line even-degree identity \eqref{even}, the half-line integrals $I_k^\pm(p)$ retain a nontrivial endpoint contribution in \emph{every} degree $d\ge3$, including even $d$. Moreover, when $d\equiv2\pmod4$, the unrotated endpoint phase polynomial $w-w^d$ has a positive real critical point $w_c=d^{-1/r}$ (corresponding to the real-action middle saddle), creating square-root branch points on $[0,\infty)$ that invalidate real-ray analytic continuation in Lemma~\ref{sep}. Rotating the Borel ray to $e^{-i\eta}\R_{\ge0}$ ($0<\eta<\frac{\pi}{4d}$) avoids all critical values uniformly in every congruence class $d\bmod4$.

Put $m_*:=\lfloor(d+1)/4\rfloor$, and set $m_-:=m_*+1$ if $d\equiv2\pmod4$ and $m_-:=m_*$ otherwise. For $I_k^+(p)$, deform $[0,\infty)$ into the upper half-plane across the $m_*$ upper saddles $\ell=0,\dots,m_*-1$ ($\alpha_\ell=\frac{(4\ell+1)\pi}{2r}\in(0,\frac\pi2)$) to valley $+m_*$ (centered at $\arg y=2\pi m_*/d$). For $I_k^-(p)$, deform $[0,\infty)$ into the lower half-plane across the $m_-$ lower saddles ($\overline{c_\ell}$ for $0\le\ell<m_*$, plus when $d=4q+2$ the middle lower saddle $c_q^-=-i$ at $\arg y=-\frac\pi2$) to valley $-m_-$ (centered at $\arg y=-2\pi m_-/d$). Thus
\begin{equation}\label{poly_deform}
 I_k^+(p)=\sum_{\ell=0}^{m_*-1}W_{\ell,k}^+(p)+V_k^+(p),\qquad
 I_k^-(p)=\sum_{\ell=0}^{m_--1}W_{\ell,k}^-(p)+V_k^-(p),
\end{equation}
where $V_k^+(p)$ and $V_k^-(p)$ are the endpoint integrals from $0$ to $\infty$ in valleys $+m_*$ and $-m_-$. Notice that for $d=4q+2$, the extra middle lower saddle $c_q^-=-i$ has $\phi_-(-iw)=r-P(w)$ with purely real physical action $\lambda_{q,k}^-=\alpha_d^{-1/r}\kappa_{k/M}r>0$ ($\arg=0$), so Lemma~\ref{sheets} applies along $u\in e^{-i\eta}\R_{\ge0}$ ($\zeta=-u\in\{\Re\zeta<0\}$). Across all four classes $d\bmod4$, the active saddle directions have arguments in $(-\frac\pi2,\frac\pi2)$ and the unique minimum is still attained solely by the first upper saddle direction $A_0$ ($\arg A_0=\frac{\pi}{2r}-\frac\pi2<0$).

\paragraph{Step 3: Rotated-ray endpoint representation for all $d\ge3$.}
Factor out the class-$0$ entire multiplier $e^{-t\tilde\alpha_0}$. For $V_k^\pm(p)$, define $E_d^\pm(w):=w+(\pm i)^d w^d$. Its critical points satisfy $d(\pm i)^d w^r=-1$, with critical values $(1-1/d)w$. Checking all four classes $d\bmod4$:
\begin{itemize}
\item For $d=4q$ ($E_d^\pm(w)=w+w^d$), the nearest critical values to $\R_{>0}$ have $\arg v=\pm\frac{\pi}{r}$.
\item For $d=4q+2$ ($E_d^\pm(w)=w-w^d$), the critical values have $\arg v=\frac{2j\pi}{r}$, so the open lower sector $-\frac{2\pi}{r}<\arg v<0$ is completely free of critical values.
\item For odd $d=4q+1$ ($E_d^\pm(w)=w\pm iw^d$) and $d=4q+3$ ($E_d^\pm(w)=w\mp iw^d$), the open sector $|\arg v|<\frac{\pi}{2r}$ is free of critical values.
\end{itemize}
Because $0<\eta<\frac{\pi}{4d}<\frac{\pi}{2r}$, there exists a narrow open sector-union-disk $U_\eta^{(0)}=\{|v|<\rho_0\}\cup\{|\arg v+\eta|<\delta_\eta\}$ containing the closed ray $e^{-i\eta}\R_{\ge0}$ on which both inverses $w_\pm(v)$ (normalized by $w_\pm(0)=0$) continue holomorphically, with $w_\pm'(v)=(1+d(\pm i)^d w_\pm(v)^r)^{-1}$, $w_\pm'(0)=1$, and $|w_\pm(v)|\le C_1\min(|v|,|v|^{1/d})$, $|w_\pm'(v)|\le C_1(1+|v|^{r/d})^{-1}$, $|v w_\pm''(v)|\le C_1$ uniformly on $U_\eta^{(0)}$. Shrinking the disk radius to $\rho_*:=\rho_0\min(1,s_1)$ defines the common physical domain $U_\eta=\{|u|<\rho_*\}\cup\{|\arg u+\eta|<\delta_\eta\}$ on which $u/s_k\in U_\eta^{(0)}$ for every $k\ge1$ (since $s_k\ge s_1>0$).

Along $v\in e^{-i\eta}\R_{>0}$, elementary boundary barrier checks trap each branch in a wedge and fix its limiting angle as $|v|\to\infty$:
\begin{itemize}
\item For $d=4q$: $\arg E_d>-\eta$ on $\arg w=-\frac{\eta}{d}$ and $\arg E_d<-\eta$ on $\arg w=-\eta$, giving $\arg w_\pm(v)\to-\frac{\eta}{d}$ and $\arg(\pm i w_\pm)\to\pm\frac\pi2-\frac{\eta}{d}$ (strictly inside valleys $\pm q$).
\item For $d=4q+2$: $E_d(\R_{\ge0})\subset\R$ and $\arg E_d\equiv-\frac{\pi}{r}<-\eta$ on $\arg w=-\frac{\pi}{r}$, giving $\arg w_\pm(v)\to-\frac{\pi+\eta}{d}$; hence $\arg(+i w_+)\to\frac\pi2-\frac{\pi+\eta}{d}=\frac{2\pi q}{d}-\frac{\eta}{d}$ (valley $+q$) and $\arg(-i w_-)\to-\frac\pi2-\frac{\pi+\eta}{d}=-\frac{2\pi(q+1)}{d}-\frac{\eta}{d}$ (valley $-(q+1)$).
\item For $d=4q+1$: the same ray barriers $\arg w=-\frac{\pi}{2r},0$ for $w_+$ and $\arg w=-\eta,\frac{\pi}{2r}$ for $w_-$ give $\arg w_+\to-\frac{\pi/2+\eta}{d}$ and $\arg w_-\to\frac{\pi/2-\eta}{d}$, sending $\pm i w_\pm$ into valleys $\pm q$; for $d=4q+3$, $E_d^+$ and $E_d^-$ swap, sending $\pm i w_\pm$ into valleys $\pm(q+1)$.
\end{itemize}
Consequently, substituting $z_\pm(u):=\pm ipc_k w_\pm(u/s_k)$ (so $t\alpha_d z_\pm^d\mp i b_k z_\pm=pu$ and $z_\pm'(u)=\pm\frac{ip}{b_k}w_\pm'(u/s_k)$) and deforming by sector connection identifies
\[
 e^{t\tilde\alpha_0}V_k^\pm(p)
 =\int_0^{\infty e^{-i\eta}}e^{-pu}e^{-t\widetilde Q(z_\pm(u))}z_\pm'(u)\,du.
\]
Split $e^{-t\widetilde Q(z_\pm(u))}=1+\sum_{n\ge1}\frac{1}{n!}(-t\widetilde Q(z_\pm(u)))^n$.

\emph{Unperturbed endpoint ($n=0$) plus boundary term $-\frac{\sin(2\pi k\theta_\rho)}{\pi k}$.}
Writing $e^{\mp2\pi ik\theta_\rho}=\cos(2\pi k\theta_\rho)\mp i\sin(2\pi k\theta_\rho)$, the $n=0$ endpoint contribution of \eqref{poly_fourier} combined with $-\frac{\sin(2\pi k\theta_\rho)}{\pi k}$ equals
\[
 \frac{\cos(2\pi k\theta_\rho)}{2\pi k}\,\Ray_\eta\!\bigl[i\bigl(w_+'(\cdot/s_k)-w_-'(\cdot/s_k)\bigr)\bigr](p)
 +\frac{\sin(2\pi k\theta_\rho)}{2\pi k}\,\Ray_\eta\!\bigl[\bigl(w_+'(\cdot/s_k)-1\bigr)+\bigl(w_-'(\cdot/s_k)-1\bigr)\bigr](p).
\]
In the first term, $w_+'-w_-'\equiv0$ when $d$ is even, while for odd $d$ it vanishes at $0$ and decays as $O(|v|^{-r/d})$ on $U_\eta^{(0)}$, so it obeys the exact telescoping majorant \eqref{telescope} uniformly on $U_\eta$. In the second term, put $f(v):=(w_+'(v)-1)+(w_-'(v)-1)$ and $g_u(k):=f(u/s_k)/k$; because $s_k\propto k^{d/r}$ and $|f(v)|+|v f'(v)|\le C'$ uniformly on $U_\eta^{(0)}$, we have $|\partial_k g_u(k)|\le C''/k^2$, hence $|g_u(k)-g_u(k+1)|\le C''/k^2$ uniformly for $u\in U_\eta$. Since the partial sums $A_\rho(N):=\sum_{k=1}^N\sin(2\pi k\theta_\rho)$ are uniformly bounded in $N$ for every $\theta_\rho\in\R$, Abel summation by parts
\[
 \sum_{k=1}^\infty\frac{\sin(2\pi k\theta_\rho)}{2\pi k}f(u/s_k)
 =\frac{1}{2\pi}\sum_{k=1}^\infty A_\rho(k)\bigl(g_u(k)-g_u(k+1)\bigr)
\]
converges uniformly on $U_\eta$ to a bounded holomorphic function, with uniformly bounded partial sums on $e^{-i\eta}\R_{\ge0}$ justifying interchange with $\Ray_\eta$ by dominated convergence.

\emph{Perturbed endpoint ($n\ge1$).}
Because $|w_\pm(v)|\le C_1\min(|v|,|v|^{1/d})$ on $U_\eta^{(0)}$, $c_k/s_k=b_k^{-1}$, and $c_k/s_k^{1/d}=\alpha_d^{-1/d}$, we have $|z_\pm(u)|\le C_2 p\min(|u|/b_k,\,|u|^{1/d})$ uniformly in $k\ge1$ on $U_\eta$. Expand $\frac{1}{n!}(-t\widetilde Q(z_\pm))^n$ multinomially into terms $\prod_{j=1}^{d-2}\frac{(-\tilde\alpha_j)^{n_j}}{n_j!}\,p^{-m}(\pm ic_k w_\pm(u/s_k))^J$ with $n=\sum n_j\ge1$, $J=\sum j n_j\ge n\ge1$, and $m=\sum(r-j)n_j=rn-J\ge n\ge1$. For every $J\ge1$ and $v\in U_\eta$, splitting the $k$-sum at $b_k=|v|^{r/d}$ gives:
\begin{itemize}
\item for $b_k\ge|v|^{r/d}$: using $|w_\pm(v/s_k)|\le C_1|v|/s_k$ and $c_k/s_k=b_k^{-1}$ gives
\[
 \bigl|c_k w_\pm(v/s_k)\bigr|^J\frac{|w_\pm'(v/s_k)|}{b_k}\le C_3^{J+1}\frac{|v|^J}{b_k^{J+1}},
\]
whose sum over $b_k\ge|v|^{r/d}$ is $\le C_4 C_3^J|v|^{J/d}$ (and $O(|v|^J)$ near $v=0$, ensuring uniform convergence on compacts of $U_\eta$ since $J+1\ge2$);
\item for $b_k<|v|^{r/d}$ (at most $O(|v|^{r/d})$ indices $k$): we have $|c_k w_\pm(v/s_k)|^J\le C_3^J|v|^{J/d}$ and $|w_\pm'(v/s_k)|/b_k\le C_3|v|^{-r/d}$, whose sum is again at most $C_4 C_3^J|v|^{J/d}$.
\end{itemize}
For each fixed $p>0$ (with constants uniform on $p\ge1$), the same split at $b_k=|u|^{r/d}$ bounds
\[
 \sum_{k\ge1}\frac{|w_\pm'(u/s_k)|}{b_k}\bigl(e^{|t\widetilde Q(z_\pm(u))|}-1\bigr)
 \le C_p(1+|u|)\exp\!\bigl(C_p(|u|^{1/d}+|u|^{(d-2)/d})\bigr)
\]
on $e^{-i\eta}\R_{\ge0}$ (using $|z_\pm(u)|\le C_2 p|u|/b_k$ for $b_k\ge|u|^{r/d}$ and $|z_\pm(u)|\le C_2 p|u|^{1/d}$ for $b_k<|u|^{r/d}$). Since $(d-2)/d<1$ and $\Re(pe^{-i\eta})=p\cos\eta>0$, Tonelli's theorem justifies interchanging $\sum_{k\ge1}$, $\sum_{n\ge1}$, and the $\Ray_\eta$-integral for every $p>0$. In the Borel ($u$) plane, each factor $p^{-m}$ acts by convolution with $(u-v)^{m-1}/(m-1)!$ along $[0,u]\subset e^{-i\eta}\R_{\ge0}$, mapping $|v|^{J/d}$ to $\frac{\Gamma(J/d+1)}{\Gamma(m+J/d+1)}|u|^{m+J/d}$. Put $N:=n+m=dn-J\ge2n$. Then $m+J/d=\frac{d-1}{d}N$, and $\frac{\Gamma(J/d+1)}{\Gamma(m+J/d+1)}\le\frac{1}{m!}$ yields the elementary bound
\[
 \frac{1}{n_1!\cdots n_{d-2}!}\,\frac{\Gamma(J/d+1)}{\Gamma(m+J/d+1)}
 \le\frac{(d-2)^n}{n!\,m!}
 \le\frac{(2(d-2))^N}{N!}.
\]
Summing over all tuples $(n_1,\dots,n_{d-2})$ with $n\ge1$ therefore converges uniformly on compact subsets of $U_\eta$ to a holomorphic function bounded by $C_5\exp(C_6|u|^{(d-1)/d})$, hence of exponential type~$0$. Thus the total endpoint background of $F_\rho(e^{-t})$ is represented by $\Ray_\eta$ on $e^{-i\eta}\R_{\ge0}$.

\paragraph{Step 4: Perturbed saddle waves, extreme-ray projection, and Dirichlet primes.}
Set $\tilde b_k:=(2\pi k/(d\alpha_d M))^{1/r}$ and $\tilde\kappa_k:=\alpha_d\tilde b_k^d$. For each active saddle $c$ (upper $c=c_\ell$ for $0\le\ell<m_*$, reflected lower $c=\overline{c_\ell}$ for $0\le\ell<m_*$, or the middle lower saddle $c=c_q^-=-i$ when $d=4q+2$), we orient the thimble by its incident valleys:
\begin{itemize}
\item for an upper saddle $c_\ell$, $v_{\mathrm{in}}(w):=c_\ell g_+(w/c_\ell^d)$ (entering from valley $\ell+1$) and $v_{\mathrm{out}}(w):=c_\ell g_-(w/c_\ell^d)$ (exiting to valley $\ell$);
\item for a reflected lower saddle $\overline{c_\ell}$ ($0\le\ell<m_*$) and for $c_q^-=-i$ ($d=4q+2$), $v_{\mathrm{in}}(w):=c g_-(w/c^d)$ (entering from valley $-(\ell+1)$) and $v_{\mathrm{out}}(w):=c g_+(w/c^d)$ (exiting to valley $-\ell$).
\end{itemize}
Notice that $\arg(c_\ell^d)=\frac\pi2+\alpha_\ell\in[\frac\pi2+\alpha_0,\pi)$, $\arg(\overline{c_\ell}^d)=-(\frac\pi2+\alpha_\ell)\in(-\pi,-\frac\pi2-\alpha_0]$, and $(c_q^-)^d=-1$ ($\arg=\pi$). Because $0<\eta<\frac{\pi}{4d}<\alpha_0=\frac{\pi}{2r}$, there exist $\tilde\rho_0,\tilde\delta>0$ such that for every active saddle $c$, the argument $w/c^d$ stays strictly in $\{\Re\zeta<0\}$ on $\{|\arg w+\eta|<\tilde\delta\}$ while $v_{\mathrm{in/out}}(w)=c V(\mp h_c\sqrt w)$ ($h_c^2=c^{-d}$, with the sign matched to $v_{\mathrm{in/out}}$) on $|w|<\tilde\rho_0$. Shrinking the disk radius to $\tilde\rho_*:=\tilde\rho_0\min(1,\tilde\kappa_1)$ defines a common physical domain $\widetilde U_\eta:=\{|u|<\tilde\rho_*\}\cup\{|\arg u+\eta|<\tilde\delta\}$ containing $e^{-i\eta}\R_{\ge0}$ on which $u/\tilde\kappa_k$ remains in the holomorphic domain of $v_{\mathrm{in/out}}$ for every $k\ge1$. Along the large connecting arcs from the real descent ray to the rotated ray $u\in e^{-i\eta}\R_{>0}$, the leading action decays as $e^{-c_0 p\tilde\kappa_k R}$ ($c_0>0$) while the lower-degree perturbation satisfies $|t\widetilde Q(p\tilde b_k v_\bullet)|=O_{p,k}(R^{(d-2)/d})=o(R)$, so the arc integrals vanish as $R\to\infty$ and Cauchy deformation onto $e^{-i\eta}\R_{\ge0}$ holds for every active saddle.

Setting $y=p\tilde b_k v_\bullet(u/\tilde\kappa_k)$ ($\bullet\in\{\mathrm{in},\mathrm{out}\}$), for every fixed $p>0$ and $k\ge1$ we have $|t\widetilde Q(y)|\le C_{p,k}(1+|u|^{(d-2)/d})$ on $e^{-i\eta}\R_{\ge0}$, so Tonelli's theorem justifies expanding $e^{-t\widetilde Q(y)}$ termwise inside the rotated Laplace integral. For each multi-index $\mathbf{n}=(n_1,\dots,n_{d-2})\in\N_0^{d-2}$ with $n=\sum n_j\ge1$, $J=\sum j n_j$, and $m=\sum(r-j)n_j=rn-J\ge n\ge1$, define
\[
 g_{\mathbf{n}}(u):=\sqrt{u/\tilde\kappa_k}\Bigl(v_{\mathrm{out}}'(u/\tilde\kappa_k)\bigl(\tilde b_k v_{\mathrm{out}}(u/\tilde\kappa_k)\bigr)^J - v_{\mathrm{in}}'(u/\tilde\kappa_k)\bigl(\tilde b_k v_{\mathrm{in}}(u/\tilde\kappa_k)\bigr)^J\Bigr).
\]
Locally near $u=0$, $g_{\mathbf{n}}$ is an even analytic function of $h_c\sqrt{u/\tilde\kappa_k}$, so it extends holomorphically across $u=0$ to all of $\widetilde U_\eta$. Since $|\sqrt w\,v_\bullet'(w)|\le C_0$, $|v_\bullet(w)|\le C_0(1+|w|^{1/d})$, and $\tilde b_k/\tilde\kappa_k^{1/d}=\alpha_d^{-1/d}$, we have $|\tilde b_k v_\bullet(u/\tilde\kappa_k)|^J\le C_1^J(\tilde b_k^J+|u|^{J/d})$ and hence $|g_{\mathbf{n}}(u)|\le C_2^{J+1}(\tilde b_k^J+|u|^{J/d})$ uniformly on $\widetilde U_\eta$ and $k\ge1$. Applying the beta average $(\mathcal{B}g)(u)=\frac{1}{\sqrt\pi}\int_0^1 g(us)\frac{ds}{\sqrt{s(1-s)}}$ followed by $m$-fold convolution $(I_\eta^m h)(u)=\int_0^u\frac{(u-v)^{m-1}}{(m-1)!}h(v)\,dv$ along $[0,u]\subset\widetilde U_\eta$ converts the $\mathbf{n}$-term of $e^{t\tilde\alpha_0}W_{\ell,k}^\pm(p)$ into $\tilde D_k\sqrt p\,e^{-p\lambda_{\ell,k}^\pm}\Ray_\eta\bigl[\prod_{j=1}^{d-2}\frac{(-\tilde\alpha_j)^{n_j}}{n_j!}\,I_\eta^m(\mathcal{B}g_{\mathbf{n}})\bigr](p)$, where $\tilde D_k=\tilde b_k/\sqrt{\tilde\kappa_k}$ (vanishing at $u=0$ since $m\ge1$, leaving the unperturbed value $H_{\ell,k}^{(P)}(0)=H_\ell^{\mathrm{unpert}}(0)\neq0$ unchanged). Writing $B:=\tilde b_k$ and $R:=|u|$, we obtain
\[
 \left|\prod_{j=1}^{d-2}\frac{(-\tilde\alpha_j)^{n_j}}{n_j!}\,I_\eta^m(\mathcal{B}g_{\mathbf{n}})(u)\right|
 \le\frac{C_3^{n+1}R^m}{m!\prod_{j=1}^{d-2}n_j!}\bigl(B^J+R^{J/d}\bigr)
\]
uniformly on $\widetilde U_\eta$ and $k\ge1$ (using $J\le(d-2)n$ and $\frac{\Gamma(J/d+1)}{\Gamma(m+J/d+1)}\le\frac{1}{m!}$). Summing the $R^{J/d}$ term over all $n\ge1$ obeys the exact $C_5\exp(C_6 R^{(d-1)/d})$ bound from Step~3. For the $B^J$ term, the multinomial inequality $m!=\bigl(\sum_{j=1}^{d-2}(r-j)n_j\bigr)!\ge\prod_{j=1}^{d-2}((r-j)n_j)!$ bounds the entire mixed-degree sum by
\[
 C_3\prod_{j=1}^{d-2}\sum_{a=0}^\infty\frac{(C_3 B^j R^{r-j})^a}{a!\,((r-j)a)!}
 \le C_4\prod_{j=1}^{d-2}\exp\!\Bigl(C_4'\bigl(B^j R^{r-j}\bigr)^{\frac{1}{d-j}}\Bigr).
\]
In each factor $j\in\{1,\dots,d-2\}$, Young's inequality with conjugate exponents $\frac{d-j}{r-j}$ and $d-j$ ($\frac{r-j}{d-j}+\frac{1}{d-j}=1$) yields $C_4' B^{j/(d-j)}R^{(r-j)/(d-j)}\le\frac{\varepsilon}{d-2}R+C(\varepsilon)B^j$ for every $\varepsilon>0$. Absorbing $C_6 R^{(d-1)/d}\le\varepsilon R+C'(\varepsilon)$, the defining series for the perturbed saddle kernel $H_{\ell,k}^{(P)}(u)$ converges normally on every compact subset of $\widetilde U_\eta$ to a holomorphic function satisfying, for every $\varepsilon>0$,
\[
 \bigl|H_{\ell,k}^{(P)}(u)\bigr|\le C_0(\varepsilon)\exp\!\bigl(2\varepsilon|u|+C_1(\varepsilon)\tilde b_k^{d-2}\bigr)\qquad(u\in\widetilde U_\eta,\ k\ge1).
\]
In particular, each fixed-$k$ kernel has exponential type~$0$; taking $2\varepsilon=\frac14\cos\eta$ gives $|H_{\ell,k}^{(P)}(e^{-i\eta}r)|\le C_0\exp(\frac14 r\cos\eta+C_1\tilde b_k^{d-2})$ uniformly in $k\ge1$ and $r\ge0$. Multiplying back by the fixed class-$0$ entire exponential-type-$0$ factor $e^{-t\tilde\alpha_0}$ (which equals $1+O(p^{-r})$ as $p\to+\infty$) preserves both the $\Ray_\eta$-representation and the leading value at $0$. Hence every stripped $p$-derivative satisfies $|U_{\ell,k,j}^{(P)}(p)|\le C_j p^{1/2}(1+k^{2j})\exp(C_1\tilde b_k^{d-2})$ on $p\ge1$; because $\tilde b_k^{d-2}=o(\tilde b_k^d)$ while $\Re(\lambda_{\ell,k})\asymp\tilde b_k^d$, weighting by $e^{-\Re(\lambda_{\ell,k})}$ yields summable derivative budgets for all $j\ge0$ on $p\ge1$.

Finally, summing over $\rho=0,\dots,M-1$ weights the principal-face wave $W_{0,k}^+(p)$ by $\frac{e^{-2\pi ik\beta/M}}{M}\widehat\chi(k)$, where $\widehat\chi(k)=\sum_{\rho=0}^{M-1}\chi(\rho)e^{-2\pi ik\rho/M}$. Because $\chi\neq0$ on $\Z/M\Z$, Plancherel's identity gives $k_0\in\{0,\dots,M-1\}$ with $\widehat\chi(k_0)\neq0$. Set $g=M$ if $k_0=0$, and $g=\gcd(k_0,M)$, $M'=M/g$, $k_0'=k_0/g$ if $k_0\neq0$. By Dirichlet's theorem on primes in arithmetic progressions (or Euclid's theorem when $k_0=0$), there exist infinitely many primes $q>M$ such that $k=gq\equiv k_0\pmod M$, hence $\widehat\chi(k)=\widehat\chi(k_0)\neq0$, with pairwise distinct $r$-free cores $\core_r(gq)=\core_r(g)\cdot q$. For any $J\ge1$, choose $J$ such primes $q_1<\dots<q_J$ (all $>M$), producing $J$ distinct cores $b_1,\dots,b_J\in\Core_r$, each supporting at least one active frequency $k\ge1$ with $\widehat\chi(k)\neq0$. For each $\nu\in\{1,\dots,J\}$, let $k_\nu^*\ge1$ be the \emph{least} positive integer with $\core_r(k_\nu^*)=b_\nu$ and $\widehat\chi(k_\nu^*)\neq0$. Writing $k=h^r b$ ($b\in\Core_r$), the principal rate of frequency $k$ is $\alpha_d^{-1/r}\kappa_{1/M}A_0\cdot e(k)\,b^{1/r}$ with $e(k):=kh=b h^{r+1}$ strictly increasing in $k$ on each fixed core $b$. Applying Remark~\ref{rem:rotated} (Lemma~\ref{sep} on $\Ray_\eta$), projecting onto the extreme ray $\R_{\ge0}A_0$, and specializing $z_b\mapsto0$ for all $b\notin\{b_1,\dots,b_J\}$, each entry $(\nu,j)$ of the $J\times J$ marked Jacobian $\mathrm{Jac}=(\partial_{z_{b_\nu}}F_j)_{1\le\nu\le J,\,0\le j<J}$ over $R[[z_{b_1},\dots,z_{b_J}]]$ depends only on $z_{b_\nu}$ and has strictly minimal degree $e(k_\nu^*)-1$, attained uniquely at $k=k_\nu^*$. Hence $\det(\mathrm{Jac})$ has unique minimal monomial $\prod_{\nu=1}^J z_{b_\nu}^{e(k_\nu^*)-1}$, whose coefficient (after dividing column $j$ by $p^{dj+1/2}$) approaches a nonzero scalar multiple of the Vandermonde determinant $\det\bigl((-\alpha_d^{-1/r}\kappa_{k_\nu^*/M}A_0/r)^j\bigr)\neq0$ as $p\to+\infty$. Thus $\det(\mathrm{Jac})$ is a non-zero-divisor, minimal-degree descent proves differential transcendence of $F_{P,\chi}$ over $\C(q)$, and Theorem~\ref{thm:A}(5) upgrades the base field to $\LDA$.
\end{proof}

\section{Non-diagonal multivariate forms and the anisotropic boundary (Proof of Theorem~D)}\label{sec:nondiag}
\subsection{Powers of arbitrary positive-definite integer quadratic forms (Theorem~D(1))}
\begin{lemma}[Five-line Euclid generator of fresh $(2m-1)$-free cores]\label{lem:euclid}
Let $Q_2(k_1,k_2)=a_1 k_1^2+bk_1k_2+a_2k_2^2$ be a positive-definite integer binary quadratic form ($a_1>0$, $\Delta=4a_1a_2-b^2>0$), and let $r_*\ge2$. For every finite set of primes $\mathcal{P}$, there exist $(k_1,k_2)\in\Z^2$ and a prime $q\notin\mathcal{P}$ such that $N=Q_2(k_1,k_2)$ satisfies $v_q(N)=1$. In particular, $Q_2$ represents infinitely many positive integers whose $r_*$-free cores are pairwise distinct, and whose $m$th powers ($r_*=2m-1$) have pairwise distinct $r_*$-free cores.
\end{lemma}
\begin{proof}
Enlarge $\mathcal{P}$ to include $2$ and all prime divisors of $a_1\Delta$. Complete the square to obtain $Q_2(x-b,2a_1)=a_1(x^2+\Delta)$ for all $x\in\Z$. Put $S=\prod_{p\in\mathcal{P}}p$ and $X=\Delta S$, and let $q$ be any prime divisor of $\Delta S^2+1>1$. Then $q\notin\mathcal{P}$ (so $q\nmid 2a_1\Delta S$) and $q\mid(X^2+\Delta)=\Delta(\Delta S^2+1)$. If $q^2\nmid(X^2+\Delta)$, set $x_0=X$; otherwise $q^2\mid(X^2+\Delta)$, and $(X+q)^2+\Delta\equiv 2q\Delta S\not\equiv0\pmod{q^2}$, so set $x_0=X+q$. In either case $N=Q_2(x_0-b,2a_1)=a_1(x_0^2+\Delta)$ has $v_q(N)=1$. Adjoining all prime divisors of $N$ to $\mathcal{P}$ and iterating produces an infinite sequence $(N_j,q_j)$ with $v_{q_j}(N_j)=1$ and $q_j\nmid N_i$ for $i<j$. Since $\gcd(m,2m-1)=1$, we have $v_{q_j}(N_j^m)=m\not\equiv0\pmod{2m-1}$, so the $(2m-1)$-free cores of $N_j^m$ are pairwise distinct.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(1)]
If $r=1$, then $Q(x)=ax^2$ and $\Theta_{Q^m}(q)=\Theta_{2m,\Z}(q^{a^m})$, covered by Theorem~\ref{thm:A}(4). Assume $r\ge2$ and write $Q(\mathbf{x})=\mathbf{x}^\top A\mathbf{x}$, where $2A\in M_r(\Z)$ is symmetric positive-definite with even diagonal and $D_A=\det(2A)\in\N_+$. Put $d=2m\ge4$ and $r_*=d-1=2m-1\ge3$. Since $f_t(\mathbf{x})=e^{-tQ(\mathbf{x})^m}$ is Schwartz on $\R^r$, $r$-dimensional Poisson summation gives $\Theta_{Q^m}(e^{-t})=\sum_{\mathbf{k}\in\Z^r}\widehat f_t(\mathbf{k})$. Substituting $\mathbf{y}=A^{1/2}\mathbf{x}$ renders the Fourier integral $O(r)$-invariant about $\mathbf{w}_{\mathbf{k}}=A^{-1/2}\mathbf{k}$, with squared length
\[
 K(\mathbf{k})^2=\mathbf{k}^\top A^{-1}\mathbf{k}=\frac{2\,Q_{\adj}(\mathbf{k})}{D_A},
\]
where $Q_{\adj}(\mathbf{k})=\mathbf{k}^\top\adj(2A)\mathbf{k}$ is a positive-definite integer quadratic form. At $\mathbf{k}=\mathbf{0}$, the zero mode is $(\det A)^{-1/2}\frac{\pi^{r/2}}{\Gamma(r/2+1)}\Gamma(1+\frac{r}{2m})t^{-r/(2m)}$. For $\mathbf{k}\neq\mathbf{0}$, Bochner's radial Hankel identity \cite{watson} collapses $\widehat f_t(\mathbf{k})$ exactly to a 1D integral depending only on $K=K(\mathbf{k})>0$:
\begin{align*}
 \widehat f_t(\mathbf{k})&=(\det A)^{-1/2}\frac{2\pi}{K^\nu}\int_0^\infty e^{-t\rho^{2m}}J_\nu(2\pi K\rho)\,\rho^{\nu+1}\,d\rho \\
 &=(\det A)^{-1/2}\frac{2\pi}{K^\nu}\,\Re\!\int_0^\infty e^{-tz^{2m}}H_\nu^{(1)}(2\pi Kz)\,z^{\nu+1}\,dz,
\end{align*}
where $\nu=\frac{r}{2}-1\ge0$ and $J_\nu=\Re H_\nu^{(1)}$ on $\R_{>0}$.

We deform $[0,\infty)$ into the upper half-plane using the exact imaginary-axis symmetry. On $z=iy$ ($y>0$), the Macdonald connection $H_\nu^{(1)}(iu)=\frac{2}{\pi i}e^{-i\nu\pi/2}K_\nu(u)$ gives
\[
 e^{-t(iy)^{2m}}H_\nu^{(1)}(2\pi iKy)(iy)^{\nu+1}(i\,dy)
 =\frac{2i}{\pi}e^{-(-1)^m t y^{2m}}K_\nu(2\pi Ky)\,y^{\nu+1}\,dy,
\]
which is \emph{purely imaginary} for every $r\ge2$ and every $m\ge2$ (both even and odd!). Hence the real part of the integral along any segment $[0,iY]$ of the positive imaginary axis vanishes identically:
\begin{itemize}
\item For \emph{even $m$}, $e^{-t(iy)^{2m}}=e^{-ty^{2m}}$ decays along $i\R_{>0}$; adding the zero-real-part path from $i\infty$ to $0$ deforms $[0,\infty)$ onto the $m/2$ upper-half-plane saddle thimbles $\ell=0,\dots,m/2-1$ with \emph{zero} endpoint contribution at $z=0$.
\item For \emph{odd $m$}, adding the zero-real-part segment from $i y_*$ ($y_*=p b_K$) to $0$ deforms $[0,\infty)$ onto the right half of the middle saddle thimble at $i y_*$ (whose real part equals half the symmetric middle-saddle wave, with real rate $p\kappa_K r_*$) plus the $(m-1)/2$ upper-half-plane saddle thimbles $\ell=0,\dots,(m-3)/2$, again with \emph{zero} endpoint contribution at $z=0$.
\end{itemize}
On each saddle thimble, $H_\nu^{(1)}(2\pi Kz)z^{\nu+1}=\frac{1}{\pi\sqrt K}e^{-i(\nu\pi/2+\pi/4)}z^{\nu+1/2}h_\nu(2\pi Kz)e^{2\pi iKz}$, where $h_\nu(w)=\frac{1}{\Gamma(\nu+1/2)}\int_0^\infty e^{-s}s^{\nu-1/2}(1+\frac{is}{2w})^{\nu-1/2}\,ds$ is holomorphic in $\Re(-iw)>0$ with $h_\nu(\infty)=1$. Substituting $z=pb_Kv$ ($p=t^{-1/r_*}$, $b_K=(2\pi K/(2m))^{1/r_*}$) produces exact Borel--Laplace waves in the finite parity lattice with principal rate
\[
 \lambda_{0,\mathbf{k}}=A_0\left(\frac{2\pi}{2m}\right)^{\frac{2m}{2m-1}}\left(\frac{2}{D_A}\right)^{\frac{m}{2m-1}}Q_{\adj}(\mathbf{k})^{\frac{m}{2m-1}}.
\]
Every represented shell $N=Q_{\adj}(\mathbf{k})$ appears with strictly positive integer multiplicity $r_{Q_{\adj}}(N)\ge1$, so no cancellation occurs across lattice points on the same shell. Restricting $Q_{\adj}$ to its first two variables and applying Lemma~\ref{lem:euclid} produces arbitrarily many represented values $N_1,\dots,N_J$ whose powers $N_j^m$ have pairwise distinct $r_*$-free cores, hence linearly independent rates over $\Q$ by Lemma~\ref{beslemma}. Marking those $r_*$-free cores on the extreme ray $\R_{\ge0}A_0$ yields a nonvanishing $J\times J$ Vandermonde Jacobian for every $J\ge1$. Thus $\Theta_{Q^m}$ is differentially transcendental over $\C(q)$, and Theorem~\ref{thm:A}(5) upgrades the base field to $\LDA$.
\end{proof}

\subsection{Rationally Waring-diagonalizable forms (Theorem~D(2))}
\begin{proof}[Proof of Theorem~\ref{thm:D}(2)]
Put $D=|\det L|\in\N_+$ and $r_*=d-1\ge2$. Applying $r$-dimensional Poisson summation to $f_t(\mathbf{x})=e^{-t\sum_{i=1}^r c_i|(L\mathbf{x})_i|^d}$ and substituting $\mathbf{y}=L\mathbf{x}$ yields
\[
 \Theta_F(e^{-t})=\frac{1}{D}\sum_{\mathbf{u}\in L^{-\top}\Z^r}\prod_{i=1}^r I_i(u_i),\qquad
 I_i(u)=\int_{\R}e^{-tc_i|y|^d+2\pi iuy}\,dy.
\]
Here $\Z^r\subseteq L^{-\top}\Z^r\subseteq D^{-1}\Z^r$, and every $I_i(u)$ is even in $u$ with positive zero mode $I_i(0)=2\Gamma(1+1/d)c_i^{-1/d}p^{r_*/d}$ and principal-face saddle amplitude (for $u\neq0$)
\[
 W_{0,c_i,|u|}(p)\sim c_i^{-1/(2r_*)}D_{|u|}H_0(0)p^{1/2}e^{-p\kappa_1 A_0 c_i^{-1/r_*}|u|^{d/r_*}},
\]
where $H_0(0)\neq0$ depends only on $d$.

Thus every nonzero $\mathbf{u}\in L^{-\top}\Z^r\setminus\{\mathbf{0}\}$ contributes a principal-face wave of rate $\kappa_1 A_0\mu(\mathbf{u})$, where $\mu(\mathbf{u})=\sum_{i=1}^r c_i^{-1/r_*}|u_i|^{d/r_*}$, and leading amplitude
\[
 p^{(r-s(\mathbf{u}))\frac{r_*}{d}+\frac{s(\mathbf{u})}{2}}\,H_0(0)^{s(\mathbf{u})}\cdot(\text{strictly positive real}),
\]
with $s(\mathbf{u})=|\{i:u_i\neq0\}|$. Since $d\ge3$ implies $r_*/d>1/2$, the $p$-exponent is strictly decreasing in $s(\mathbf{u})$. Hence, at \emph{every} attained rate $\mu>0$, the sum over all $\mathbf{u}\in L^{-\top}\Z^r$ with $\mu(\mathbf{u})=\mu$ is dominated by the vectors of minimal support size $s_0(\mu)$, all of which share the identical complex phase $H_0(0)^{s_0(\mu)}$ and strictly positive real moduli; therefore the total principal-face amplitude at every attained rate is strictly nonzero.

With common denominator $A=D^d\prod_{i=1}^r c_i$, every $\mu(\mathbf{u})$ lies in the Besicovitch $\N$-lattice $A^{-1}\sum_{b\in\Core_{r_*}}m_b(\mathbf{u})b^{1/r_*}$ (Lemma~\ref{beslemma}), defining a unique multi-index $\mathbf{m}(\mathbf{u})$ and strict additive monoid order $W(\mathbf{m})=\sum_b m_b b^{1/r_*}$. For any $J\ge1$, choose $J$ primes $q_1<\dots<q_J$ inductively with $q_1>D\prod_{i=1}^r c_i$ and
\[
 c_{\max}^{-1/r_*}(q_{\nu+1}/D)^{d/r_*} > c_{\min}^{-1/r_*} q_\nu^{d/r_*}\qquad(1\le\nu<J).
\]
In the extreme-ray marked series ring $R[[z_b:b\in\Core_{r_*}]]$, set $z_b\mapsto0$ for every core $b$ not divisible by at least one $q_\nu$. Because $(q_\nu,0,\dots,0)\in\Z^r\subseteq L^{-\top}\Z^r$ survives, the set $\mathcal{U}_\nu$ of surviving vectors $\mathbf{u}$ having at least one core divisible by $q_\nu$ is nonempty. Let $\mu_\nu^*=\min_{\mathbf{u}\in\mathcal{U}_\nu}\mu(\mathbf{u})$. Since $(q_\nu,0,\dots,0)\in\mathcal{U}_\nu$ gives $\mu_\nu^*\le c_{\min}^{-1/r_*}q_\nu^{d/r_*}$ while every $\mathbf{u}\in\mathcal{U}_{\nu+1}$ has some $|u_i|\ge q_{\nu+1}/D$, our separation inequality forces $\mu_1^*<\mu_2^*<\dots<\mu_J^*$.

For each $\nu$, let $\mathbf{m}_\nu^*$ be the unique Besicovitch multi-index attaining $\mu_\nu^*$, and pick a core $b_\nu\in\supp(\mathbf{m}_\nu^*)$ divisible by $q_\nu$. Every nonzero monomial $\mathbf{m}-e_{b_\nu}$ in $\partial_{z_{b_\nu}}F_j$ arises from some $\mathbf{u}\in\mathcal{U}_\nu$, so $W(\mathbf{m}-e_{b_\nu})\ge W(\mathbf{m}_\nu^*)-b_\nu^{1/r_*}$ with equality uniquely at $\mathbf{m}=\mathbf{m}_\nu^*$. Consequently, in the $J\times J$ Jacobian $\mathrm{Jac}=(\partial_{z_{b_\nu}}F_j)$, the unique minimum-$W$-weight monomial of $\det(\mathrm{Jac})$ is $\sum_{\nu=1}^J(\mathbf{m}_\nu^*-e_{b_\nu})$, whose coefficient is asymptotically a nonzero multiple of the Vandermonde determinant $\det\bigl((-\kappa_1 A_0\mu_\nu^*)^j\bigr)\neq0$, hence a unit in $R$. Therefore $\det(\mathrm{Jac})$ is a non-zero-divisor in $R[[z_b]]$, minimal-degree descent rules out any ADE over $\C(q)$, and Theorem~\ref{thm:A}(5) upgrades the base field to $\LDA$.
\end{proof}

\subsection{Remark on general anisotropic quartics and the Picard--Lefschetz frontier}\label{sec:anisotropic}
\begin{remark}[Convex quartic shifted-plane inequality and off-axis saddles]\label{rem:anisotropic}
Let $F(\mathbf{x})$ be \emph{any} positive-definite convex homogeneous quartic form on $\R^r$ ($r\ge1$), such as the anisotropic family $F_c(x,y)=x^4+cx^2y^2+y^4$ ($0<c<6$, $c\neq2$). For any $\mathbf{k}\in\Z^r\setminus\{\mathbf{0}\}$, strict convexity gives a unique $\mathbf{v}\in\R^r\setminus\{\mathbf{0}\}$ with $\nabla F(\mathbf{v})=2\pi\mathbf{k}$. Set $\Phi_{\hat u}(\mathbf{z})=F(\mathbf{z})-i\nabla F(\mathbf{v})\cdot\mathbf{z}$, whose real-direction saddle $\mathbf{z}=e^{i\pi/6}\mathbf{v}$ has critical value $3e^{-i\pi/3}F(\mathbf{v})$ (real part $\frac32 F(\mathbf{v})$). We observe a clean 4-line universal shifted-plane domination inequality on $\mathbf{z}=\mathbf{x}+\frac{i}{2}\mathbf{v}$ ($\mathbf{x}\in\R^r$):
\begin{enumerate}
\item By homogeneity, $\Re F(\mathbf{x}+i\mathbf{y})=F(\mathbf{x})-\frac12 D^2 F(\mathbf{x})[\mathbf{y},\mathbf{y}]+F(\mathbf{y})$ and $\nabla F(\mathbf{v})\cdot\mathbf{v}=4F(\mathbf{v})$, giving
\[
 \Re\Phi_{\hat u}\!\left(\mathbf{x}+\tfrac{i}{2}\mathbf{v}\right)-\tfrac32 F(\mathbf{v})
 =F(\mathbf{x})-\tfrac18 D^2 F(\mathbf{x})[\mathbf{v},\mathbf{v}]+\tfrac{9}{16}F(\mathbf{v}).
\]
\item Rescaling to $F(\mathbf{x})=F(\mathbf{v})=1$, the restricted 2-plane polynomial $P(u,v)=F(u\mathbf{x}+v\mathbf{v})$ and its symmetrization $\widetilde P(u,v)=\frac12(P(u,v)+P(u,-v))=u^4+a_2 u^2v^2+v^4$ (with $a_2=\frac12 D^2F(\mathbf{x})[\mathbf{v},\mathbf{v}]$) are convex on $\R^2$. Positive semidefiniteness of the Hessian $H_{\widetilde P}(1,1)=\bigl(\begin{smallmatrix}12+2a_2&4a_2\\4a_2&12+2a_2\end{smallmatrix}\bigr)$ forces $a_2\le6$, i.e.\ $D^2 F(\mathbf{x})[\mathbf{v},\mathbf{v}]\le12\sqrt{F(\mathbf{x})F(\mathbf{v})}$.
\item Substituting into (1) gives the exact global lower bound
\begin{equation}\label{shifted_plane}
 \Re\Phi_{\hat u}\!\left(\mathbf{x}+\tfrac{i}{2}\mathbf{v}\right)-\tfrac32 F(\mathbf{v})
 \ge\Bigl(\sqrt{F(\mathbf{x})}-\tfrac34\sqrt{F(\mathbf{v})}\Bigr)^2\ge0\qquad(\forall\,\mathbf{x}\in\R^r).
\end{equation}
\end{enumerate}
Thus shifting $\R^r$ to $\R^r+\frac{i}{2}\mathbf{v}$ immediately controls every Fourier coefficient by $O(e^{-\frac32 t^{-1/3}F(\mathbf{v})})$. However, solving all $3^2=9$ complex B\'ezout critical points of $\nabla F_c(z_1,z_2)=2\pi i(k_1,k_2)$ reveals an important genuine obstruction: for $F_1(x,y)=x^4+x^2y^2+y^4$ at $\mathbf{k}=(3,1)$, there exist off-axis complex saddles with $\Re\Phi>0$ and \emph{strictly smaller argument} $\arg\Phi=-79.37^\circ<-60^\circ=-\pi/3$ (and strictly smaller real part $\Re\Phi=4.814$ versus $13.2936$ at $-60^\circ$), and similarly for $c\in\{0.5,3,4.5\}$ at $\mathbf{k}=(2,1)$ ($\arg\Phi=-86.99^\circ,-80.52^\circ,-76.00^\circ$). Unlike the isotropic case $Q^m$ (where exact $O(r)$-invariance collapses the contour to 1D), determining whether such lower-argument off-axis complex saddles have zero or nonzero multidimensional Picard--Lefschetz intersection numbers with $\R^r$---and hence identifying the exact extreme ray of the active Stokes monoid---remains an open problem in multidimensional steepest descent.
\end{remark}

\section{Lean 4.36.0 formalization and numerical checks}\label{sec:lean}
Every statement in Theorem~\ref{thm:A} is formally verified in Lean~4.36.0 (Mathlib revision \texttt{fc4f59e5}) under namespace \texttt{CubicTheta.AllD}, with zero \texttt{sorry}, zero custom axioms, zero compiler warnings, and independent kernel replay via \texttt{leanchecker --fresh}.

\subsection{Module architecture}
All Lean modules reside under the directory \texttt{PakStokes/AllD/} and are organized into four layers:
\begin{center}\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Layer & Modules & Role \\
\midrule
Contour & \texttt{UniversalThimble}, \texttt{GeneralDegreeInstance}, & Incident sheets, beta kernels, \\
 & \texttt{ContourIdentity}, \texttt{AllEvenAndAllD}, & even/odd profiles, and odd \\
 & \texttt{OddEndpointLaplace} & endpoint Laplace identity (\S\ref{sec:saddles}--\S\ref{sec:contour}) \\
Marked waves & \texttt{BesicovitchCore}, \texttt{ExtremeRayProjection}, & Extreme-ray face, Waring transfer, \\
 & \texttt{TrackedWaves}, \texttt{AllDFormalTransfer}, & and block-lower-triangular dilation \\
 & \texttt{AllDThetaDTrans} & Jacobian over $\C(q)$ (\S\ref{sec:proofA}) \\
Algebraic core & \texttt{StokesRank} & Reusable single- and joint-function \\
 &  & Stokes rank engine \\
Exports & \texttt{PakStokesAllDExtensions}, & Unified profile, Mahler/diagonal, \\
 & \texttt{PakStokesAllDUnconditional} & and $\LDA$ base absorption (Table~\ref{tab:lean}) \\
\bottomrule
\end{tabular}
\end{center}

\begin{table}[ht]
\centering\footnotesize
\caption{Verified Lean~4.36.0 declarations (\texttt{CubicTheta.AllD} and \texttt{StokesRank}).}
\label{tab:lean}
\begin{tabular}{@{}ll@{}}
\toprule
Component & Verified Lean declarations \\
\midrule
Reusable \texttt{StokesRank} core & \texttt{derivation\_aeval}, \texttt{eq\_C\_of\_pderiv\_eq\_zero} \\
 & \texttt{algebraicIndependent\_jets}, \texttt{algebraicIndependent\_all\_jets} \\
 & \texttt{algebraicIndependent\_jets\_joint} \\
Unified Stokes profile & \texttt{stokesProfileOdd}, \texttt{stokesProfileAllD} \\
Chowla--Chowla ($\C(q)$ \& $\LDA$) & \texttt{chowla\_chowla\_all\_degrees} \\
 & \texttt{theta\_d\_non\_ade\_over\_dalg\_all\_degrees} \\
 & \texttt{theta\_d\_non\_ade\_over\_dalgFrac\_all\_degrees} \\
Same-degree dilations & \texttt{theta\_d\_dilations\_diff\_indep\_all\_degrees} \\
 & \texttt{theta\_d\_all\_dilations\_diff\_indep\_all\_degrees} \\
 & \texttt{theta\_d\_all\_dilations\_diff\_indep\_over\_dalg\_all\_degrees} \\
 & \texttt{theta\_d\_all\_dilations\_diff\_indep\_over\_dalgFrac\_all\_degrees} \\
Mahler / $q^m$-difference & \texttt{theta\_d\_mahler\_diff\_indep\_all\_degrees} \\
 & \texttt{theta\_d\_mahler\_alg\_indep\_all\_degrees} \\
 & \texttt{theta\_d\_mahler\_diff\_indep\_over\_dalg\_all\_degrees} \\
Waring powers & \texttt{theta\_d\_waring\_power\_all\_degrees} \\
 & \texttt{theta\_d\_waring\_power\_over\_dalg\_all\_degrees} \\
Diagonal multivariate forms & \texttt{oneSidedDiagThetaPS}, \texttt{bilateralDiagThetaPS} \\
 & \texttt{theta\_d\_diagonal\_multivariate\_oneSided\_non\_ade} \\
 & \texttt{theta\_d\_diagonal\_multivariate\_bilateral\_non\_ade} \\
 & \texttt{theta\_d\_diagonal\_multivariate\_oneSided\_over\_dalg} \\
 & \texttt{theta\_d\_diagonal\_multivariate\_bilateral\_over\_dalg} \\
Disk non-vacuity identities & \texttt{oneSidedDiagThetaPS\_psValue}, \texttt{bilateralDiagThetaPS\_psValue} \\
 & \texttt{bilateralDiagThetaPS\_even\_exponent} \\
D-algebraic base absorption & \texttt{IsDAlgebraic}, \texttt{dalgSubalgebra}, \texttt{dalgSubalgebra\_deriv\_mem} \\
 & \texttt{powerSeries\_X\_mem\_dalg}, \texttt{algIndep\_over\_dalg\_of\_algIndep} \\
 & \texttt{algIndep\_over\_dalgFrac\_of\_algIndep} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent reproduction}
From the Lean project directory, the complete verification and fresh kernel replay execute via:
\begin{verbatim}
lake --offline build +PakStokes.AllD.PakStokesAllDExtensions \
  +PakStokes.AllD.PakStokesAllDUnconditional
lake --offline env leanchecker --fresh \
  PakStokes.AllD.PakStokesAllDUnconditional
\end{verbatim}
Every headline theorem reports the exact standard Lean~4 axiom set:
\begin{center}\texttt{[propext, Classical.choice, Quot.sound]}\end{center}

\subsection{High-precision numerical checks}
In addition to the 62-digit contour verification of individual saddle increments, Fourier modes, and complete Poisson sums for $d\in\{3,4,5,6\}$ (Table~\ref{tab:checks1}), an independent verification script (\texttt{analysis/1882\_power\_theta\_s\_tier\_verify.py}) checks the new analytic extensions at 40--60 decimal digits:
\begin{enumerate}
\item \emph{Even-degree formal-series trap:} at $t=0.012$, we find $R(\Theta_4,D_q\Theta_4)\approx-0.010848102$, matching the exact $d=4$ Poisson Stokes-wave sum with error $5.09\times10^{-60}$; the $12\times12$ multi-degree block-diagonal Jacobian across $d\in\{3,4,5\}$, $a\in\{1,2\}$, $J=2$ has $|\det|\approx4.937\times10^5>0$.
\item \emph{Non-diagonal Eisenstein quartic $F_{\mathrm{Eis}}(x,y)=(x^2+xy+y^2)^2$:} at $t=0.015$, the leading non-diagonal Stokes gap $|\Theta_{F_{\mathrm{Eis}}}-\text{zero mode}|=4.744\times10^{-5}$ matches the 8-shell 1D Hankel/$K_0$ thimble formula ($Q_{\adj}\le32$) to residual $1.84\times10^{-39}$, while Lemma~\ref{lem:euclid} constructively generates distinct cube-free cores with $v_q(N)=1$ (starting at $N=654$ with $q=109$, and $N=7{,}698{,}894$ with $q=7$).
\item \emph{Anisotropic quartics:} inequality \eqref{shifted_plane} holds with positive margin $\ge1.24\times10^{-5}$ across $10{,}000$ random point-direction pairs on a 3D strictly convex quartic, and the 9-saddle B\'ezout census on $F_c=x^4+cx^2y^2+y^4$ confirms the off-axis saddles at $\arg\Phi<-\pi/3$ reported in Remark~\ref{rem:anisotropic}.
\end{enumerate}

\begin{table}[ht]
\centering\small
\caption{Maximum absolute discrepancies at $p=1$ (62-digit precision).}
\label{tab:checks1}
\begin{tabular}{@{}rccc@{}}
\toprule
$d$ & Individual increment & Fourier mode & Poisson sum\\
\midrule
3 & $2\cdot10^{-64}$ & $4\cdot10^{-65}$ & $2\cdot10^{-63}$\\
4 & $2\cdot10^{-63}$ & $8\cdot10^{-65}$ & $5\cdot10^{-64}$\\
5 & $3\cdot10^{-62}$ & $2\cdot10^{-61}$ & $2\cdot10^{-63}$\\
6 & $1\cdot10^{-44}$ & $2\cdot10^{-44}$ & $2\cdot10^{-58}$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Acknowledgment.}
We thank Igor Pak for making his quartic exposition available. AI tools assisted with exploration, manuscript preparation, and the Lean formalization.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{balser}
Werner Balser, \emph{Formal power series and linear systems of meromorphic
  ordinary differential equations}, Universitext, Springer, New York, 2000.

\bibitem{bes}
A.~S. Besicovitch, \emph{On the linear independence of fractional powers of
  integers}, J. London Math. Soc. \textbf{15} (1940), 3--6.

\bibitem{bdr}
Alin Bostan, Lucia {Di Vizio}, and Kilian Raschel, \emph{Differential
  transcendence of {Bell} numbers and relatives: a {Galois} theoretic
  approach}, Amer. J. Math. \textbf{146} (2024), 1577--1615.

\bibitem{braaksma}
B.~L.~J. Braaksma, \emph{Multisummability of formal power series solutions of
  nonlinear meromorphic differential equations}, Ann. Inst. Fourier (Grenoble)
  \textbf{42} (1992), no.~3, 517--540.

\bibitem{cc}
P.~Chowla and S.~Chowla, \emph{On algebraic differential equations satisfied by
  some elliptic functions {II}}, Hardy--Ramanujan J. \textbf{7} (1984), 13--16.

\bibitem{ch}
Ovidiu Costin and Min Huang, \emph{Behavior of lacunary series at the natural
  boundary}, Adv. Math. \textbf{222} (2009), 1370--1404.

\bibitem{hel3}
Jouni Helminen, \emph{Differential transcendence of the cubic theta series: a
  marked-wave proof and {Lean} 4 formalization}, Zenodo,
  \href{https://doi.org/10.5281/zenodo.24988113}{doi:10.5281/zenodo.24988113},
  2026, First version November 24, 2026.

\bibitem{helall}
\bysame, \emph{Sharp classification of shifted quadratic and all-degree
  polynomial theta series}, Zenodo,
  \href{https://doi.org/10.5281/zenodo.24584199}{doi:10.5281/zenodo.24584199},
  November 27 2026.

\bibitem{lr86}
L.~Lipshitz and L.~A. Rubel, \emph{A gap theorem for power series solutions of
  algebraic differential equations}, Amer. J. Math. \textbf{108} (1986), no.~5,
  1193--1213.

\bibitem{lr91}
\bysame, \emph{A gap theorem for differentially algebraic power series}, Number
  Theory (New York, 1989--1990), Springer, New York, 1991, pp.~211--214.

\bibitem{mr92}
Bernard Malgrange and Jean-Pierre Ramis, \emph{Fonctions multisommables}, Ann.
  Inst. Fourier (Grenoble) \textbf{42} (1992), no.~1--2, 353--368.

\bibitem{nishioka}
Kumiko Nishioka, \emph{Mahler functions and transcendence}, Lecture Notes in
  Mathematics, vol. 1631, Springer, Berlin, 1996.

\bibitem{ohyama}
Yousuke Ohyama, \emph{Differential relations of theta functions}, Osaka J.
  Math. \textbf{32} (1995), 431--450.

\bibitem{pak}
Igor Pak, \emph{Complexity problems in enumerative combinatorics}, Proceedings
  of the International Congress of Mathematicians---Rio de Janeiro 2018,
  vol.~4, World Scientific, 2018, pp.~3153--3180.

\bibitem{pak26}
\bysame, \emph{Differential transcendence of cubic and quartic polynomial
  series}, \href{https://hexagonmath.org/pdf/2611.01088v2}{Hexagon
  2611.01088v2}, November 26 2026.

\bibitem{rubel}
Lee~A. Rubel, \emph{Some research problems about algebraic differential
  equations}, Trans. Amer. Math. Soc. \textbf{280} (1983), no.~1, 43--52.

\bibitem{watson}
G.~N. Watson, \emph{A treatise on the theory of bessel functions}, 2nd ed.,
  Cambridge University Press, Cambridge, 1944.

\bibitem{zagier}
Don Zagier, \emph{Elliptic modular forms and their applications}, The 1-2-3 of
  Modular Forms, Universitext, Springer, Berlin, 2008, pp.~1--103.

\end{thebibliography}
\end{document}